\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,pdfauthor={Xuyang Peng},pdftitle={Which Goods Must Be Abundant to Guarantee Fair Division?}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Which Goods Must Be Abundant\\to Guarantee Fair Division?}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix additive valuations over \(t\) types of indivisible goods. Which types must be abundant to guarantee a complete fair allocation whatever the remaining stocks are? The answer separates exact envy-freeness (EF) from envy-freeness up to any good (EFX): five agents can require all \(t\) types to be abundant for EF, whereas for EFX every nonnegative profile has a single sufficient type.

\emph{Exact envy-freeness.} We answer the characterization question of Gorantla, Marwaha and Velusamy (SODA 2023): every sufficiently large inventory admits complete EF exactly when \(g\Z^t\) and the groups' utility-preserving integer trades generate \(\Z^t\), where \(g\) is the gcd of the group sizes. On \(g\)-divisible stocks our constructive \(O(n^2/(g\delta))\) threshold for \(n\) agents matches the two-group lower bound at small angular separation \(\delta\), resolving the threshold question of Gagushin, Mertzanidis and Psomas. We also characterize which prescribed sets of types suffice for EF, and bound the number of types needed, exactly in the worst case for nonnegative valuations.

\emph{EFX.} Let \(\eta\) be the least positive entry after scaling each nonzero row to maximum one. A full-support type \(c\) suffices with \(O(n^3t^2/\eta^2)\) copies, independently of bid spacing, whenever every nonproportional nonzero column has a bid of at least one copy of \(c\). Every mixed-support type suffices with \(O(pqt(n+q^2)/(\eta^3\sqrt\gamma))\) copies, where \(p\) agents value it, \(q=n-p\) ignore it, and \(\gamma\) measures the angular separation of row directions on projections containing it.

\emph{The inventory space.} EF inventories have a finite basis in each residue class modulo \(n\). EFX inventories are semilinear even for irrational valuations, and every unbounded family of exceptions lies in a single integer-multiple full-support class. Hence sufficiency of a prescribed full-support type, or of any prescribed set, reduces to finitely many unit-coin tests, and least thresholds are computable for real algebraic input.

We formalize Theorems~\ref{th:div}, \ref{th:main}, \ref{th:rich} and~\ref{th:one}, the five-agent example and Section~\ref{sec:space} in Lean~4, including the finite-basis and least-threshold algorithms for real algebraic input.
\end{abstract}
\section*{Introduction}
Suppose a warehouse can order as many copies as it likes of certain goods, but has no control over the other stocks. Which goods should it replenish to guarantee a fair division of the entire inventory?

For any \(t\ge2\), five agents with positive additive valuations can require all \(t\) types to be abundant for exact envy-freeness (EF). For envy-freeness up to any good (EFX), every nonnegative additive profile has a single type whose abundance suffices for every choice of the other stocks. This sharp contrast runs through the entire paper: exact EF is governed by rigid integer-trade arithmetic that can fail on a single outside copy, whereas EFX's single-good deletion buffer converts arithmetic obstructions into local pricing and geometric separation.

Our results are organized in three layers around this contrast:
\begin{enumerate}
\item \emph{Exact envy-freeness: arithmetic characterization and optimal thresholds} (Sections~\ref{sec:stable}--\ref{sec:rich}, Appendices~\ref{app:arithmetic}--\ref{app:alg}). We settle the all-types characterization of Gorantla, Marwaha and Velusamy~\cite{gmv}, close the \(g\)-divisible threshold gap of Gagushin, Mertzanidis and Psomas~\cite{gmp} to the tight order \(\Theta(n^2/(g\delta))\), and characterize sufficient subsets, their minimum size and their selection complexity.
\item \emph{EFX: one abundant type suffices} (Section~\ref{sec:one}, Appendices~\ref{app:full-coin}--\ref{app:mixed-coin}). We prove polynomial stock thresholds for single-type EFX---gap-free in the full-support regime via a shifted grid, and universal for every mixed-support type via separated population settlement---and also establish a \(t\)-independent bound when all types grow.
\item \emph{The inventory space: semilinearity and finite decidability} (Section~\ref{sec:space}). Contrasting the finite mod-\(n\) basis of EF inventories with the localization of unbounded EFX exceptions, we prove semilinearity of EFX inventories even for irrational valuations and reduce prescribed-type and prescribed-set EFX sufficiency to finitely many unit-coin tests.
\end{enumerate}

A sufficient set must work even when all outside stocks are zero. We therefore begin with the case where every type can be replenished.

\paragraph{The SODA 2023 characterization problem.}
Gorantla, Marwaha and Velusamy~\cite[Section 1.3, second question]{gmv} ask \emph{which profiles admit complete EF at every inventory with at least \(M\) copies of each type, for some profile-dependent \(M\)}. Their Theorem~1.3 covers sufficiently large stocks divisible by the gcd \(g\) of the valuation-group sizes. Writing \(\nu_i\) for a representative row of group \(i\), Theorem~\ref{th:main} gives the equivalence
\[
  \text{complete EF at every sufficiently large stock}
  \quad\Longleftrightarrow\quad
  \underbrace{g\Z^t+\sum_i\{u\in\Z^t:\nu_i\cdot u=0\}}_{\displaystyle\Lambda}=\Z^t .
\]
Agents belong to the same valuation group if their rows are positive multiples of one another, with all zero rows forming one group. Identical bundles within each group yield stock totals divisible by \(g\). Equal-value bundles may differ by an integer trade \(u\) satisfying \(\nu_i\cdot u=0\). They generate the additional residues, and a sufficiently large inventory \(k\) admits complete EF exactly when \(k\in\Lambda\).

\paragraph{The FOCS 2026 question on the stock threshold.}
For stocks divisible by \(g\), how many copies of each good suffice? Gorantla, Marwaha and Velusamy~\cite[Section 1.3, first question]{gmv} asked for an explicit threshold for arbitrary numbers of groups and types. Gagushin, Mertzanidis and Psomas~\cite[end of Section 3]{gmp} obtained \(O(tn^3/(g\delta^2))\), where \(n\) is the number of agents, \(t\) the number of types and \(\delta\) a lower bound on the angle between distinct valuation directions. They explicitly left open whether the gap to the two-group lower bound of \(\Omega(n^2/(g\delta))\) could be closed in this generality.

Theorem~\ref{th:div} closes this gap. It gives a constructive \(O(n^2/(g\delta))\) threshold per type for complete EF on \(g\)-divisible stocks, for any number of groups and types. The upper bound is independent of \(t\) because at most one coordinate needs rounding at a vertex of a box cut by a halfspace. For every \(t\ge2\) and proper divisor \(g\mid n\), the two-group instances of Gorantla, Marwaha and Velusamy~\cite[Theorem 2.23]{gmv} attain the matching lower bound at sufficiently small \(\delta\). Thus \(\Theta(n^2/(g\delta))\) is the worst-case order when the number of groups is allowed to vary. For \(n/g\ge3\), the example following Theorem~\ref{th:div} extends the match to all \(0<\delta\le\pi/2\).

\paragraph{When only some types are abundant.}
Consider two agents who value two goods at \((1,\sqrt 2)\) and three who value them at \((1,\sqrt 3)\). Suppose exactly three copies of the second good arrive. Under EF, agents with the same values must receive equal utility. Irrationality forces them to receive identical bundles, so each member of the second group gets one copy of the second good. How many extra copies of the first good should each member of the first group get? The first group requires at least \(\sqrt 2\), the second allows at most \(\sqrt 3\), and there is no integer between them. Ordering more of the first good can never repair this inventory. Yet ordering enough of both goods works. For these same agents every inventory admits complete EFX by the two-type theorem of Gorantla, Marwaha and Velusamy~\cite{gmv}.

The same group sizes explain why EF may require arbitrarily many abundant types. Take any \(t\ge 2\) and give each group a distinct valuation direction with positive, rationally independent entries. A single copy of any one type cannot be shared in identical bundles within a group of two or three. Every sufficient set must therefore contain that type. Conversely, coprimality of the group sizes guarantees EF once all \(t\) types are abundant.

\paragraph{Model.}
There are \(n\ge 2\) agents and \(t\ge 1\) types. Write \([t]=\{1,\ldots,t\}\), \(\N=\{0,1,\ldots\}\), and \(k=(k_1,\ldots,k_t)\in\N^t\) for the inventory. The entry \(v_{az}\) of the valuation matrix is agent \(a\)'s utility for one copy of type \(z\). Write \(v_a(X)=\sum_z v_{az}X_z\). An allocation consists of bundles \(X_a\in\N^t\) with \(\sum_a X_a\le k\). Equality means that the allocation is complete. Our two fairness requirements are
\[
\begin{array}{lll}
 \mathrm{EF}  & v_a(X_a)\ge v_a(X_b) & \text{for every }a,b,\\[2pt]
 \mathrm{EFX} & v_a(X_a)\ge v_a(X_b)-v_{az}
     & \text{for every }a,b\text{ and every }z\text{ with }X_{bz}>0 .
\end{array}
\]
For EFX the entries are nonnegative and the comparison includes a removed copy worth zero to the observer (the stronger variant often denoted \(\mathrm{EFX}_0\) in the literature, which makes our positive existence and threshold results strictly stronger than restricting deletion to positively valued goods, \(\mathrm{EFX}_+\); as noted in Section~\ref{sec:space}, our semilinearity and finite-test characterizations also hold verbatim for \(\mathrm{EFX}_+\)). For EF we allow signed values in the inventory lattice and in the description of individual inventories, covering goods and chores with agent-dependent signs~\cite{aciw}. The universal type-selection results for EF concern nonnegative values.

We call a set \(H\subseteq[t]\) \emph{sufficient} for a fairness requirement if there is an integer \(M\) such that every \(k\) satisfying \(k_z\ge M\) for all \(z\in H\) admits a complete allocation with that requirement. The bound can depend on the fixed profile and on \(H\). Every stock outside \(H\) may be zero, bounded, or much larger than the stocks in \(H\). For \(H=\varnothing\) this is the assertion of existence at every inventory.

A \emph{class on \(H\)} is a valuation group for the rows restricted to \(H\). Members of such a class can disagree on the other goods.

\paragraph{Which sets suffice for EF?}
Choose a set \(H\) to replenish. Suppose everyone values some good in \(H\). With no outside goods the lattice test must hold for every sufficiently large inventory on \(H\). With one outside item its recipient must be able to compensate the other agents in her projected class. After normalizing their valuations to agree on \(H\), the payment must lie between the two highest bids in the class and be attainable by trading whole copies of goods in \(H\). A singleton class can take the item directly. Theorem~\ref{th:rich} shows that these tests, one per outside type and the pure-stock test, suffice for \emph{every} outside inventory. When some agents value no good in \(H\), the criterion is simpler. Each outside type may be valued positively by at most one of those agents. When all agents have distinct nonzero valuation directions, Theorem~\ref{th:count} bounds the number of types needed. At positive values, logarithmically many in \(n\) suffice. Allowing zeros gives an exact worst case of \(\lfloor n/2\rfloor\) for \(n\ge6\). For rational valuations one can test a given set in polynomial time. Finding a smallest sufficient set is NP-hard even for binary valuations (Proposition~\ref{prop:selection}).

\paragraph{Which single types suffice for EFX?}
For a full-support type \(c\), measure each agent's bids in units of her value for one copy of \(c\). Suppose every nonconstant bid column reaches one. Theorem~\ref{th:one} gives a sufficient stock of \(O(n^3t^2P/m)\), where \(P\) and \(m\) are the highest and lowest positive bids. The bound is independent of the smallest difference between distinct bids. Even agents with nearly equal bids can trade at nearby prices because EFX allows a shortfall covered by deleting any one physical good. A minimum-sum column qualifies when all values are positive.

For a mixed-support type \(c\), the \(q\) agents who ignore it must be compensated in other goods. Every such type suffices. Write \(p=n-q\), let \(\eta\) be the least positive entry after normalizing each nonzero row to maximum one, and let \(\gamma\) measure angular separation on projections containing \(c\) as in Section~\ref{sec:one}. The threshold is \(O(pqt(n+q^2)/(\eta^3\sqrt\gamma))\). When \(p=1\), the sole positive valuer can take both the outside pool and the remainders of the abundant stocks, giving \(O(n^2t/(\eta^2\sqrt\gamma))\). All three bounds hold over arbitrary stocks of every other good.

To see where the choice matters, suppose a replenishable good is worth more to everyone than the entire outside inventory. At multiples of \(n\) copies, the agents must divide this good equally and still solve the original EFX problem on the outside goods (Proposition~\ref{prop:coin}).

\paragraph{Which inventories are feasible?}
Fix the valuations and consider the whole set of feasible inventories in \(\N^t\). For EF, adding one copy of a type to every bundle preserves all comparisons. The feasible inventories in each residue class modulo \(n\) therefore have a finite basis of minimal elements, computable for algebraic valuations (Theorem~\ref{th:basis}). For EFX, a newly added copy creates a new deletion to check.

Theorem~\ref{th:semi} shows that the EFX inventories are semilinear even for irrational valuations. For rational valuations this follows by clearing denominators in the allocation constraints and projecting onto the inventory coordinates. Irrational inequalities can behave quite differently. For example, the strip \(0\le\sqrt{2}\,x-y<1\) contains infinitely many points of \(\N^2\) but no infinite arithmetic progression with a nonzero integer step, since each such step changes \(\sqrt{2}\,x-y\) by a fixed nonzero amount. Every infinite semilinear set contains such a progression.

The EFX proof identifies where exceptions could persist as stocks grow. After omitting globally valueless goods, consider a sequence of infeasible inventories in which each stock is fixed or tends to infinity. If the growing goods distinguish two valuation classes, the construction of Section~\ref{sec:one} gives complete EFX. If all agents agree on relative prices and two growing prices have an irrational ratio, the attainable payment differences are dense, so integer trades can approximate compensation closely enough for EFX. The only remaining possibility for an unbounded sequence is that every growing valuation column is a positive integer multiple of one growing full-support column. On the resulting slices the outside stocks are bounded, and allocating the common integer denominations reduces to integer inequalities and congruences. This gives semilinearity. It also reduces the question of whether a prescribed full-support type suffices to finitely many EFX tests, each with bounded outside stocks and copies of one unit-valued good (Theorem~\ref{th:singleton-test}). For algebraic valuations, these tests and the effective inventory description decide whether any prescribed set suffices and compute its least common stock threshold when it does (Corollary~\ref{cor:efx-prescribed}). Table~\ref{tab:summary} summarizes the main characterizations and stock thresholds established in the paper.

\paragraph{Lean formalization.}
We formalize Theorems~\ref{th:div}, \ref{th:main}, \ref{th:rich} and~\ref{th:one}, the five-agent example and all of Section~\ref{sec:space} in Lean~4. This includes the full-support and mixed-support EFX constructions and their explicit stock bounds. The EF inventory-lattice and finite-basis results allow signed real valuations; the sufficient-set and EFX results use nonnegative valuations. For entries in a common real algebraic number field, the development computes EF bases with witnessing allocations, Presburger descriptions of EFX inventories, and least common stock thresholds for prescribed sets. The proofs, theorem index and build instructions are available at \url{https://github.com/Galuisss/fair-inventories-lean}.

\begin{table}[t]
\centering
\caption{Summary of main characterizations and stock thresholds. Here \(g=\gcd_i n_i\), \(\delta\) is the minimum angle between distinct nonzero valuation directions, \(\sigma=\sin(\min\{\delta,\pi/2\})\), \(d_+\) is the number of nonzero valuation directions, \(B_0\) bounds the reciprocal least positive normalized entry in nonsingleton groups (Section~\ref{sec:one}), \(V\) is the maximum primitive integer height, \(\eta\) is the least positive entry after scaling nonzero rows to maximum one, and \(\gamma=\min(1,\min(1-\cos\theta))\) over distinct projected directions containing \(c\).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Setting & Regime & Criterion / Stock threshold & Reference \\
\midrule
\multicolumn{4}{@{}l}{\emph{I. Exact envy-freeness: arithmetic characterization and optimal thresholds}} \\
\addlinespace[2pt]
EF, all types & \(k\in g\Z^t\) & \(O(n^2/(g\delta))\), tight for \(n/g\ge 3\) & Thm.~\ref{th:div} \\
EF, all types & Large arbitrary \(k\) & Complete EF iff \(k\in\Lambda\); all large iff \(\Lambda=\Z^t\) & Thm.~\ref{th:main} \\
EF, all types & Rational rows & \(M_0+O(nV\min\{d,1+\omega(g/q)\})\), tight & Thm.~\ref{th:rational}, \ref{th:sharp} \\
EF, set \(H\) & \(Z_H\ne\varnothing\) / \(Z_H=\varnothing\) & Support test / \(\Lambda_H=\Z^H\) and \([p_2,p_1]\cap\Gamma_C\ne\varnothing\) & Thm.~\ref{th:rich} \\
EF, min \(|H|\) & Distinct rows & \(2+\lfloor\log_2(n/3)\rfloor\) (\(v>0,n\ge 3\)); \(\lfloor n/2\rfloor\) (\(v\ge0,n\ge6\)) & Thm.~\ref{th:count} \\
\midrule
\multicolumn{4}{@{}l}{\emph{II. EFX: one abundant type suffices}} \\
\addlinespace[2pt]
EFX, one \(c\) & Full, nonprop.\ \(p_z\ge1\) & \(O(n^3t^2 P/m)=O(n^3t^2/\eta^2)\), gap-free & Thm.~\ref{th:one}(1), App.~\ref{app:full-coin} \\
EFX, one \(c\) & Mixed (\(p,q\)) & \(O(pqt(n+q^2)/(\eta^3\sqrt\gamma))\) & Thm.~\ref{th:one}(2), App.~\ref{app:mixed-coin} \\
 & Mixed (\(p=1\)) & \(O(n^2t/(\eta^2\sqrt\gamma))\) & Thm.~\ref{th:one}(2), App.~\ref{app:mixed-coin} \\
EFX, all types & Positive demand & \(O(nd_+(1+B_0)/\sigma)\), independent of \(t\) & Thm.~\ref{th:efx} \\
\midrule
\multicolumn{4}{@{}l}{\emph{III. The inventory space: semilinearity and finite decidability}} \\
\addlinespace[2pt]
EF / EFX space & All \(k\in\N^t\) & Finite mod-\(n\) basis (EF); semilinear (EFX) & Thm.~\ref{th:basis}, \ref{th:semi} \\
EFX, set \(H\) & Prescribed \(H\) & Finite unit-coin reduction; computable least \(M\) & Thm.~\ref{th:singleton-test}, Cor.~\ref{cor:efx-prescribed} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Related work}

\paragraph{Compensating with goods.}
Bentert et al.~\cite{bbdjk} fix an initial allocation and ask whether adding copies from a pool can eliminate envy. With integer valuations, unlimited supplies and no budget cap, they give a polynomial-time characterization. Their algorithm first resolves comparisons within classes of agents whose valuations on the pool are proportional. Within such a class, the gcd of the item values determines the attainable payment differences. This is the integer-valued case of the transfer group \(u_C\cdot\Z^H\) in Theorem~\ref{th:rich}. Their algorithm chooses how many copies to use. Our problem prescribes the entire inventory, including its residues, and lets us choose who receives each outside item. The projected lattice in Theorem~\ref{th:rich} accounts for the prescribed totals. Allocating the outside goods freely lets us reduce their entire test to one copy of each type.

\paragraph{Subsidies and mixed goods.}
Halpern and Shah~\cite{hs} show that divisible monetary subsidies can make a given allocation envy-free exactly when no cyclic reassignment of its bundles increases total utility. When each item is worth at most one to each agent, Brustle et al.~\cite{bdnsv} show that one can choose an allocation requiring at most one dollar per agent and at most \(n-1\) dollars in total. In the five-agent example above, enough of a divisible first good would let the two groups receive per-person shares differing by any amount in \([\sqrt2,\sqrt3]\). With whole copies the attainable differences are integers. Bei et al.~\cite{blllu} instead divide a fixed supply of divisible and indivisible goods. Their EFM allocation requires exact EF toward a bundle containing a positive amount of divisible resource and EF up to one good toward a purely indivisible bundle. In our EFX construction every copy used for compensation remains a physical good, and deleting even the cheapest such copy must cover the envy gap.

\paragraph{Control by adding or deleting items.}
Aziz, Schlotter and Walsh~\cite{asw} ask how few items a planner must add or delete so that an envy-free allocation exists under ordinal preferences extended by itemwise comparisons. Boehmer et al.~\cite{bbhkl} study deletion from a given allocation with additive utilities, subject to a bound on the number or welfare of the donated goods. Here the planner may allocate the retained stock afresh. At sufficiently large stocks Theorem~\ref{th:main} identifies the minimum number of deletions with a distance in \(\Z^t/\Lambda\). Each item deleted subtracts one generator, and reaching zero suffices for a complete EF allocation of the remainder.

\paragraph{Complete EFX at unrestricted stocks.}
The third question of Gorantla, Marwaha and Velusamy~\cite[Section 1.3]{gmv} asks about complete EFX with three or more types of goods at arbitrary multiplicities. For two types of goods and strictly positive values, Davidiuk et al.~\cite{ddis} obtain EFX together with Pareto optimality. With the restriction instead on the rows of the valuation matrix, Prakash HV et al.~\cite{hgnv} prove existence for at most three distinct agent valuations, with arbitrarily many goods. Theorem~\ref{th:one} allows arbitrarily many distinct valuations and types and obtains exact EFX once a suitable type is abundant. Existence at every inventory remains open.

\begingroup
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup

\section{Exact envy-freeness at large stocks}\label{sec:stable}
Write $d$ for the number of full valuation groups, $n_i$ for the size of group $i$, $\nu_i$ for its representative row, and $g=\gcd_i n_i$. If present, the zero group has representative zero. Let $\delta$ be a lower bound on the angle between distinct nonzero group directions. We begin with $g$-divisible stocks. The construction first assigns the same bundle to everyone in a group. Equal-value trades within a group will account for all other attainable residues.

\subsection{Correcting one inventory congruence at a time}
Let $\sigma=\sin(\min\{\delta,\pi/2\})$, using $\sigma=1$ if there are fewer than two nonzero directions. Inequalities and congruences on vectors below are coordinatewise.
\begin{theorem}\label{th:div}
If $k\in g\Z^t$ and $\min_z k_z\ge M_0=4(n^2/g)(1+1/\sigma)$, there is a complete envy-free allocation with identical bundles within each group. For $d=1$ one may take $M_0=0$.
\end{theorem}

\begin{lemma}\label{lem:menu}
For any group $j$, integer $s\ge2$ and residue $\zeta\in\Z^t$, there exist possibly signed integer increments $b_i$ with $b_j=0$, $b_i\equiv\zeta\bmod s$ for $i\ne j$, and $\norm{b_i}_\infty\le s(1+1/\sigma)$. They satisfy $\nu_i\cdot b_i\ge \nu_i\cdot b_\ell$ for all $i,\ell$.
\end{lemma}
\begin{proof}
For each $i\ne j$ project $\nu_i$ onto the halfspace $H_j=\{y:\nu_j\cdot y\le0\}$, obtaining $w$. If $\nu_i\cdot \nu_j\le0$, then $w=\nu_i$. Otherwise $w$ is the orthogonal projection onto $\nu_j^\perp$. Thus $\nu_i\cdot w=\norm{w}_2^2$ and $\norm{w}_2\ge\sigma\norm{\nu_i}_2$. Choose
\[
 x=s\norm{\nu_i}_\infty w/\norm{w}_2^2
\]
for $\nu_i\ne0$, and $x=0$ for $\nu_i=0$. We have $x\in H_j$, $\nu_i\cdot x=s\norm{\nu_i}_\infty$ and $\norm{x}_2\le s/\sigma$.

We use the following grid-rounding fact throughout. In a box with endpoints on a rectangular grid of steps $d_z$, maximize a linear objective $a\cdot y$ under one linear inequality $e\cdot y\le\beta$. An optimal vertex has at most one coordinate strictly between its bounds: otherwise a nonzero direction on two interior coordinates parallel to the cutting hyperplane contradicts extremality. Round that coordinate to the next grid point in the direction that does not increase $e\cdot y$. This preserves feasibility and loses at most $\max_z d_z|a_z|$ relative to the real optimum. Enclose $x$ in a box of side $s$ on $\zeta+s\Z^t$ and apply the fact with objective $\nu_i$ and constraint $H_j$. The resulting candidate $y_i$ satisfies $\nu_j\cdot y_i\le0\le\nu_i\cdot y_i$ and $\norm{y_i}_\infty\le s(1+1/\sigma)$.

Give the reference group zero. Every other group takes a favorite from the candidate list $\{y_\ell:\ell\ne j\}$. Its own candidate is worth at least zero to it, and none of the candidates is worth more than zero to the reference. This proves every ordered comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:div}]
Put $a_i=n_i/g$, $R=n/g$ and $K=k/g$. Start at modulus $m=1$ with accumulated increments $h_i=0$. Maintain $m\mid R$ and $E=(K-\sum_i a_i h_i)/m\in\Z^t$. If $m<R$, choose a prime $s\mid R/m$ and a group $j$ with $s\nmid a_j$. Apply Lemma~\ref{lem:menu} with $\zeta\equiv-a_j^{-1}E\bmod s$. Then
$\sum_i a_i b_i\equiv(R-a_j)\zeta\equiv E\bmod s$.
Add $mb_i$ to $h_i$ and multiply $m$ by $s$. The invariant persists. The same update works for any divisor $s>1$ of $R/m$ coprime to $a_j$.

Each updated modulus is at least twice the preceding one and the final modulus is $R$. Their sum is therefore less than $2R$, so $\norm{h_i}_\infty\le2R(1+1/\sigma)$. At $m=R$ give every group the common additional vector $E$. The total becomes $k$. For $\bar h=\sum_i n_i h_i/n$ the final bundle is $k/n+h_i-\bar h$, which is nonnegative by the threshold. All pairwise comparisons hold under addition and common translation. With one group an equal division suffices.
\end{proof}

For goods, the bound is $O(n^2/(g\delta))$ since $0<\delta\le\pi/2$. For every proper divisor $g$ of $n$ and $t\ge2$, Gorantla, Marwaha and Velusamy~\cite[full version, Theorem 2.23]{gmv} give a two-group lower bound of order $n^2/(g\delta)$ for sufficiently small $\delta$ (one may take $\delta\le1/96$ in their construction). For $R=n/g\ge3$ the following obstruction extends the match over the remaining goods angles. Take group sizes $g(R-1),g$, rows $(1,0),(0,1)$ and both stocks equal to $gF$, where $F=(R-1)(R-2)-1=R(R-3)+1$. In an EF allocation all members of the first group receive the same number $a$ of the first type, and every other agent receives at most $a$. Thus
\[
             (R-1)a\le F\le Ra.
\]
The left side implies $a\le R-3$, the right side $a\ge R-2$. Here $F\ge R^2/9$ and the angle is $\pi/2$. Additional zero-valued types may have the same stocks. Together these bounds give worst-case order $\Theta(n^2/(g\delta))$ over instances with the specified $n,g,t,\delta$ and a variable number of groups. For $R=2$ the large-angle endpoint behavior differs.

\subsection{The stable inventory lattice}
The preceding theorem supplies every sufficiently deep multiple of $g$. To determine which other stocks it can reach, consider an exchange which is worth exactly zero within one group. It changes the aggregate stock without changing the utilities that must agree. Write $D(k)$ for the minimum number of items left unassigned by any partial EF allocation.
\begin{theorem}\label{th:main}
Define the integer indifference lattices, the inventory lattice and its quotient by
\[
 L_i=\{u\in\Z^t:\nu_i\cdot u=0\},\qquad
 \Lambda=g\Z^t+\sum_{i=1}^d L_i,\qquad Q=\Z^t/\Lambda .
\]
A complete envy-free allocation always requires $k\in\Lambda$. There exists $M\ge0$ such that every $k\in\Lambda$ with $\min_z k_z\ge M$ admits a complete envy-free allocation. For any such threshold $M$, the condition $\min_z k_z\ge M+g-1$ suffices for
\[
 D(k)=\min\{\norm{a}_1:a\in\Z_{\ge0}^t,\ [a]=[k]\text{ in }Q\}.
\]
More precisely, the formula holds whenever $k_z\ge M+h_z-1$ for every $z$, where $h_z$ is the order of $[e_z]$ in $Q$. In particular, all sufficiently large inventories are feasible precisely when $\Lambda=\Z^t$.
\end{theorem}

Within group $i$, envy-freeness forces all bundles to have the same $\nu_i$-value. Subtract the bundle of one reference member from each member's bundle. The group's total is an $n_i$-fold multiple plus an element of $L_i$. This proves the necessity of $k\in\Lambda$.

We next construct a bounded inventory for any attainable residue. Write $\overline L_i$ for the image of $L_i$ modulo $g$. Let $\rho_i$ be the covering radius in the infinity norm of $L_i$ in its real span, taking $\rho_i=0$ for $L_i=0$. Thus every point of this span is within $\rho_i$ of a point of $L_i$. The radius is finite by any lattice fundamental parallelepiped.
\begin{lemma}\label{lem:balanced}
For any $r\in\overline L_i$ there is an envy-free allocation of an inventory congruent to $r$ modulo $g$, with at most $4n\rho_i$ copies of each type.
\end{lemma}
\begin{proof}
Take any lift $\ell\in L_i$ of $r$. For $j=0,\ldots,g$ choose $y_j\in L_i$ within $\rho_i$ of $j\ell/g$, with $y_0=0$ and $y_g=\ell$. The $g$ differences $b_j=y_j-y_{j-1}$ all have value zero to group $i$ and are within $2\rho_i$ of the same vector $\ell/g$. Assign them to $g$ distinct members of this group. Each remaining member takes $b_1$. Every other group uniformly takes a favorite among the $g$ bundles. This is envy-free. Its inventory is congruent to $\ell$, since both $n_i-g$ and every other group size are multiples of $g$. Translate all bundles by the negative of their coordinatewise minimum. Congruence and envy-freeness persist, and each bundle now has entries between zero and $4\rho_i$.
\end{proof}

Consequently, if a residue $r$ belongs to $\sum_{i\in I}\overline L_i$, every inventory in that residue with each coordinate at least $M_0+4n\sum_{i\in I}\rho_i$ is feasible. Indeed, sum the allocations of Lemma~\ref{lem:balanced} and apply Theorem~\ref{th:div} to the divisible remainder. Choosing $I$ to contain all groups gives a uniform threshold $M$ for every residue of $\Lambda$. This proves the sufficiency assertion in Theorem~\ref{th:main}.

\begin{proof}[Proof of the disposal formula in Theorem~\ref{th:main}]
For any actual discard $a$, necessity applied to $k-a$ gives $[a]=[k]$. Since $k$ is a candidate, there is a nonnegative representative $a$ of minimum length. If $a_z\ge h_z$, then $a-h_z e_z$ is a shorter nonnegative representative of the same class. Thus $a_z\le h_z-1$ for every $z$. Under the coordinatewise hypothesis, $k-a$ belongs to $\Lambda$ and every remaining stock is at least $M$. A complete allocation of $k-a$ attains the minimum. Finally $h_z\mid g$ because $ge_z\in\Lambda$, so the uniform bound $M+g-1$ suffices. Equivalently, the answer is the directed distance from zero to $[k]$ in $Q$, with arcs that add one $[e_z]$.
\end{proof}

\begin{corollary}\label{cor:rank}
Let $r$ be the smallest, over the groups, of the dimension over $\Q$ of the span of the coordinates of a valuation row. For all sufficiently large $k$, $D(k)\le r(g-1)$. The bound is sharp.
\end{corollary}
\begin{proof}
The group $\Z^t/L_i$ is isomorphic to the additive group generated by the coordinates of $\nu_i$. It is free of rank $r_i$, where $r_i$ is the rational rank of the row. Reduction modulo $g$ and passage to the further quotient give $|Q|\le g^r$. If $g=1$ the claim follows. Otherwise adjoin item classes one at a time, retaining only those which enlarge the generated subgroup. Each index $s_j$ divides $g$ and $\prod_j s_j=|Q|$. Writing a class from the last extension back to the first uses each generator at most $s_j-1$ times. Since $(s-1)/\log s$ increases for $s>1$, the total is at most $(g-1)\log|Q|/\log g\le r(g-1)$.

For $r\ge2$ take two groups of size $g$ and $t=r$, with distinct positive valuation directions whose individual rows have rationally independent coordinates. Then $Q=(\Z/g)^r$ and stocks congruent to $-1$ in every coordinate attain the bound. For $r=1$ take two groups of size $g$ with rows $(1,1)$ and $(1,1+g)$. Their integer indifferences all preserve the sum of the coordinates modulo $g$, and the first row identifies the two item classes. Thus every item represents the same generator of $\Z/g$, giving equality at total stock congruent to $-1$.
\end{proof}

The integer kernel also distinguishes rational independence from pairwise irrational ratios. Theorem 2.25 of the arXiv version of~\cite{gmv} claims the necessity of divisibility under pairwise irrational ratios within each row. Two groups of size two with rows $(1,\sqrt2,1+\sqrt2)$ and $(1,\sqrt3,1+\sqrt3)$ meet that ratio condition. Both rows value $(1,1,0)$ and $(0,0,1)$ equally. Assign the first bundle to one person and the second to the other three. The inventory $(1,1,3)$ is feasible, as are all common translations of this allocation. Rational independence of the coordinates within each row gives the divisibility conclusion directly.

Appendix~\ref{app:arithmetic} gives a dimension-independent stock bound for rational valuations and proves its sharpness (Theorems~\ref{th:rational} and~\ref{th:sharp}). Appendix~\ref{app:alg} gives algorithms for constructing a complete allocation and minimizing disposal in the stable range (Theorem~\ref{th:rankalg} and Proposition~\ref{prop:algorithm}). We now apply the inventory lattice to the types that can be replenished.

\section{Which types suffice for exact envy-freeness?}\label{sec:rich}
Completing our arithmetic analysis of exact EF, we now fix a subset \(H\) of replenishable types and suppose all values are nonnegative. With the outside stocks set to zero, Section~\ref{sec:stable} gives the lattice obstruction on \(H\). We determine what the outside goods add to that obstruction, then ask how small a sufficient set can be.

\subsection{The price of one outside item}
Write \(Z_H=\{a:v_{a,H}=0\}\) for the agents indifferent to \(H\). When \(Z_H\) is empty, partition the agents into classes \(C\) on \(H\). Within each class rescale each agent's \emph{whole} row so that its restriction to \(H\) is a common row \(u_C\). Denote the remaining bids by \(w_{az}\). The group \(\Gamma_C=u_C\cdot\Z^H\subseteq\R\) consists of the amounts this class can transfer by changing an integer bundle on \(H\). Write \(g_H=\gcd_C |C|\) and
\[
 \Lambda_H=g_H\Z^H+\sum_C\ker_{\Z}u_C .
\]
This is exactly the inventory lattice of the economy restricted to the replenishable types.

\begin{theorem}\label{th:rich}
If \(Z_H\ne\varnothing\), then \(H\) is EF-sufficient exactly when each outside type is valued positively by at most one agent in \(Z_H\).

If \(Z_H=\varnothing\), then \(H\) is EF-sufficient exactly when \(\Lambda_H=\Z^H\) and each outside type \(z\) passes the following test in at least one class \(C\). A singleton class passes automatically. In any other class let \(p_1\ge p_2\) be the highest and second-highest bids for \(z\), counting ties. The test is
\[
                    [p_2,p_1]\cap\Gamma_C\ne\varnothing .
\]
\end{theorem}
\begin{proof}
Consider \(Z_H\ne\varnothing\) first. A single outside copy cannot satisfy two zero-projection agents who both want it. Conversely, distribute the outside inventory in complete rounds of \(n\) identical copies per type, one copy per person per round. Give the remainder of each type to its unique interested agent in \(Z_H\), or to any member of \(Z_H\) if none is interested. Relative to the common rounds, every agent in \(Z_H\) has received everything she values.

For each abundant type with positive demand, distribute complete rounds among just its positive valuers, and give its remainder to one member of \(Z_H\). An abundant type of zero demand can also go to that member. Among the agents outside \(Z_H\), everyone receives the same outside bundle and a largest share of rounds on every abundant coordinate that matters to her. In comparing with \(Z_H\), each such agent has growing utility on at least one abundant coordinate. The outside remainders and the valued abundant remainders in any competing bundle are bounded by \(n-1\) per type. This yields a uniform threshold.

Now suppose all projections are nonzero. Pure \(H\)-inventories force \(\Lambda_H=\Z^H\) by Theorem~\ref{th:main}, since every residue occurs arbitrarily deep. With just one outside item, look at its recipient's class. All other members have the same abundant utility, by their mutual EF comparisons. Its excess over the recipient's abundant utility is an element of \(\Gamma_C\). It must cover everyone else's bid and be at most the recipient's bid. This gives the price condition.

Conversely, for each outside type choose a passing class and a highest bidder in it. Find \(\ell\in\Z^H\) whose value lies in the indicated interval, taking \(\ell=0\) for a singleton. Give that bidder the item and abundant bundle \(-\ell\), temporarily allowing negative entries. Give everyone else zero. All within-class comparisons hold. Normalize the projected directions to Euclidean unit vectors \(\widehat u_C\). Give every member of \(C\) the same additional vector \(\lfloor L\widehat u_C\rfloor\). In the units of a normalized observer from \(C\), her margin over another class \(C'\) increases by
\[
       L(1-\widehat u_C\cdot\widehat u_{C'})+O(1).
\]
The coefficient is positive. Choose \(L\) to meet all cross-class comparisons, then translate everyone's abundant bundle by the same integer vector to make the bundles nonnegative. We now have a complete EF allocation using exactly one outside item and a fixed quantity of abundant goods.

Distribute full outside rounds as before. Use one copy of the corresponding fixed allocation for each outside remainder item. This consumes a bounded inventory on \(H\) because each outside remainder is less than \(n\). The residual inventory is pure \(H\), in the full lattice, and still above the threshold of Theorem~\ref{th:main} if the original stocks were large enough. Adding the allocations preserves every EF comparison.
\end{proof}

For a single replenishable good \(c\) valued by everyone, pure inventories of \(nq+1\) copies already obstruct EF. If some agents give \(c\) value zero, the exact criterion is that no two of them want the same outside type. Thus a good ignored by exactly one person always suffices.

\subsection{How many types must be replenishable?}
Let \(h_{\rm EF}\) denote the minimum size of an EF-sufficient set when such a set exists. Here we assume all full rows are nonzero and pairwise nonproportional. Taking all types then gives singleton classes and ensures existence. As the example in the introduction shows, the distinct-direction assumption matters.

\begin{theorem}\label{th:count}
Assume the full rows are nonzero and pairwise nonproportional. At strictly positive values and \(n\ge3\),
\[
                 h_{\rm EF}\le 2+\lfloor\log_2(n/3)\rfloor .
\]
Equality is possible for \(n=3,6\) and for all \(n=2^m\ge4\). At nonnegative values the exact worst case is \(\lfloor n/2\rfloor\) for \(n\ge6\). The values for \(n=2,3,4,5\) are respectively \(2,2,2,3\).
\end{theorem}
\begin{proof}
\emph{Positive prices.} With all projections nonzero, a singleton class suffices because its size makes \(g_H=1\), and it accepts every outside item. Suppose all entries are positive. Some pair of columns has a class of at most \(n/3\) rows grouped by their ratio. To see this, suppose every ratio class were larger. Then any two columns induce at most a bipartition. Fix one denominator column. There must be two distinct nontrivial bipartitions relative to it, since one common bipartition could distinguish at most two full row directions. On the common refinement, the two normalized columns take values in \(\{a,b\}\) and \(\{c,d\}\), with \(0<a<b\) and \(0<c<d\). If all four cells occur, the ratios include at least three values since \(a/d<a/c<b/c\). At least one class has size at most \(n/3\). If three cells occur, the two cells adjacent to the missing corner each form a whole side of a bipartition and each has more than \(n/3\) members. The remaining cell has fewer than \(n/3\), and its ratio differs from both its neighbors. This again contradicts the supposition.

Starting in the small class, add a column that separates two current members relative to the fixed denominator in the chosen pair. Keep a smallest new subclass. Each addition at least halves its size, giving a singleton within the stated number of columns. For \(n=2\), two columns distinguish the two rows.

\emph{Positive examples.} For \(n=3\), any single full-support column leaves a single class of size \(3\) and fails on pure inventories not divisible by \(3\), matching \(2+\lfloor\log_2(3/3)\rfloor=2\). For sharpness at \(n=2^m\), index agents by binary strings of length \(m\). In column \(j\) use values \(1,p_j\) according to bit \(j\), where \(p_1=3\) and \(p_j=5\) for \(j>1\). These rows are pairwise nonproportional since a factor different from one in column one cannot occur in column two. If column \(j\) is omitted, pair the agents who differ only at bit \(j\) and set all outside stocks to zero. Each pair has equal utility, and all unit values are odd. Each pair must receive an even total number of items. An arbitrarily large odd total on any nonempty selection gives a contradiction. The empty selection fails on a single good. For six agents use the six nonconstant rows in \(\{1,3\}^3\). On any two columns the ratios \(1,3,1/3\) each occur twice, and the primitive prices in each pair are odd. The same parity argument applies.

\emph{Supports with zeros.} For the nonnegative upper bound let \(s\) be the largest support size of a column. If \(s=n\), start with a full-support denominator and repeatedly split a class as above. At most \(1+\lfloor\log_2 n\rfloor\le\lfloor n/2\rfloor\) columns suffice for \(n\ge6\). If \(s\le1\) every item can go to its sole interested agent. Otherwise start with a support of size \(2\le s<n\). Whenever two uncovered agents still want a common outside type, add that type. Each addition covers at least two new agents. If any agents remain uncovered at termination, Theorem~\ref{th:rich} applies and at most \(\lfloor n/2\rfloor\) types were selected.

If coverage became complete, each selected column has a zero somewhere, so its coordinate unit belongs to the integer kernel of some projected class. The pure lattice is full. Agents first covered at different steps belong to different classes. For \(s\le3\) each outside column has at most three positive bidders in total, so at least one of the two or more classes has at most one positive bidder and can take the item at price zero (or is a singleton). For \(s\ge4\) let \(h\) be the number of selected types and let \(\ell\ge2\) be the number first covered at the final step. These \(\ell\) agents form one class since their only nonzero selected coordinate is the last. Using that coordinate as denominator, at most \(\lfloor\log_2\ell\rfloor\) further types isolate a singleton. The inequalities
\[
 n\ge s+2(h-2)+\ell,\qquad 2\lfloor\log_2\ell\rfloor\le\ell
\]
give the desired bound. For a lower bound take \(\lfloor n/2\rfloor\) disjoint pairs. Give each pair a shared type and each individual a private type, all positive values equal to one. An unpaired agent also has a private type. Fewer selected types leave some pair untouched. One copy of their common good then defeats EF.

\emph{Small populations.} For \(n=2,3\) the preceding choices give at most two columns, and full support requires at least two. For \(n=4,5\) the preceding \(s<n\) argument still applies, and a full-support denominator gives at most three columns. For four with a denominator, normalize it to one. A column with a uniquely occurring price already isolates a singleton together with the denominator. Otherwise each nonconstant column splits the rows two against two, and two different splits occur. If both columns are positive their ratios take at least three values. If just one contains zeros, its two positive bidders have different prices on the other and give singleton classes. If both contain zeros, their union misses exactly one agent. In each case two columns suffice. To see why five can require three, take a center and four leaves. Two common goods \(A,B\) have constant prices \(6,10\). Four further types have value \(15\) precisely to the center and the corresponding leaf. Two edge types miss at least two agents who want a common good. The two common types alone make pure stock with \(k_A\equiv1\bmod5\) impossible to equalize. With one common and one edge type, the two class value groups are \(3\Z,6\Z\) if the common type is \(A\), and \(5\Z,10\Z\) if it is \(B\). Neither class can pay the price of the other common type. This exhausts the two-type selections.
\end{proof}

\begin{proposition}\label{prop:selection}
For rational nonnegative input, testing a specified \(H\) is polynomial-time. Deciding whether some \(H\) of size at most \(b\) is EF-sufficient is NP-complete even for distinct nonzero binary rows and nonzero columns.
\end{proposition}
\begin{proof}
Use support tests when \(Z_H\ne\varnothing\). Otherwise normalize each projected row to primitive integer prices. Then \(\Gamma_C=\Z\), so rounding the second bid up tests the bid interval. An integer normal form tests fullness of the lattice~\cite{kb}.

Reduce from Set Cover~\cite{karp}, with every element in some set. Make two agents per element, one type per set valued by both copies of every element it contains, a private type for each agent, and one additional agent who values only her own private type. A set cover leaves only the additional agent uncovered and hence suffices. Conversely, if the selected set types miss an element, at least one of its two private types must be selected, since otherwise two zero projections want the same outside good. Replace each such private choice by an original set containing the element, and drop any remaining private choices. This yields a cover of at most the selected size. Every row has its own private coordinate, as required.
\end{proof}

\section{One abundant type for EFX}\label{sec:one}
In stark contrast to exact EF---where five agents can force all \(t\) types to be abundant and a single outside copy can rule out a candidate set \(H\) because no integer payment lies between two bids---EFX always admits a single sufficient type. Under EFX the payment may leave a gap, provided every good in the envied bundle covers it upon removal. A common translation of all bundles preserves comparisons after deleting an old good. Deleting a \emph{new} good tests the old envy gap against the value of that good. Our constructions keep track of the cheapest physical good in each receiving bundle for precisely this reason.

Call the chosen type \(c\) a coin. Normalize each nonzero valuation row to maximum entry one and let \(\eta\) be the smallest positive entry. Let \(\gamma\) be the minimum of \(1\) and the numbers \(1-\cos\theta\) for pairs of distinct nonzero row directions restricted to a common set \(J\ni c\). In particular \(\gamma=1\) if no such pair occurs. Although this minimum ranges over all subsets \(J\ni c\), Lemma~\ref{lem:minor-angle} shows that \(\gamma\ge\Delta^2/(4t)\) whenever some \(2\times2\) minor of the row-normalized matrix is nonzero, where \(\Delta\) is the smallest absolute nonzero \(2\times2\) minor. When \(c\) has full support we also use coin units \(a_{iz}=v_{iz}/v_{ic}\). Write \(P=\max_{i,z}a_{iz}\) and \(m=\min_{i,z:\,a_{iz}>0}a_{iz}\).

\begin{theorem}\label{th:one}
For nonnegative additive valuations, a single type \(c\) can be chosen so that every inventory with \(k_c\ge M\) admits complete EFX, uniformly over all other stocks. The following choices have polynomial stock thresholds.
\begin{enumerate}
\item For a full-support \(c\), suppose each nonzero column outside the ray of \(c\) satisfies \(\max_i a_{iz}\ge1\). Then \(M=O(n^3t^2 P/m)\), hence \(M=O(n^3t^2/\eta^2)\). In particular any minimum-sum column of a strictly positive matrix qualifies.
\item Every mixed-support \(c\) qualifies. If \(p\) agents value it positively and \(q=n-p>0\) agents ignore it, one can take
\[
 M=O\!\left(\frac{pqt(n+q^2)}{\eta^3\sqrt\gamma}\right).
\]
For \(p=1\) one can take \(M=O(n^2t/(\eta^2\sqrt\gamma))\).
\end{enumerate}
\end{theorem}

Two elementary observations about zero values will be used several times. First, rotate bundles along any directed cycle of strict envy. The participants all improve and keep the previous set of bundles available for comparison, so EFX persists. Finitely many allocations are possible. Repeating leaves an acyclic envy graph and an agent whose bundle nobody envies. Globally valueless items may be given to that agent. Conversely deleting such items preserves EFX. Second, the charity theorem of Chaudhury et al.~\cite{charity} gives a partial EFX allocation in which every participating agent weakly prefers her own bundle to the entire unassigned pool. In particular, a globally indifferent agent can take that pool from an allocation to all the others, producing complete EFX at every stock. If everyone is indifferent, any allocation works. In what follows we may suppress globally zero rows in this way and omit globally zero columns.

\begin{proof}[Proof of Theorem~\ref{th:one}]
For part~(1), Appendix~\ref{app:full-coin} constructs a complete EFX allocation whenever \(k_c\) reaches the explicit threshold~\eqref{eq:full-budget}, which is \(O(n^3t^2P/m)\); the hypothesis of part~(1) is the standing assumption there, because a column lies outside the ray of \(c\) exactly when it is nonconstant in coin units. Row normalization gives \(P\le1/\eta\) and \(m\ge\eta\). If all values are positive and \(c\) has minimum column sum, then every column \(z\) has some agent with \(v_{iz}\ge v_{ic}\), that is, \(a_{iz}\ge1\). For part~(2), Appendix~\ref{app:mixed-coin} gives the explicit thresholds~\eqref{eq:mixed-budget} and~\eqref{eq:single-budget}. For existence, suppress globally zero rows and omit globally valueless columns as above. Either some column has mixed support and part~(2) applies, or the matrix is strictly positive and part~(1) applies to a minimum-sum column.
\end{proof}

\subsection{Technical overview of the single-type EFX constructions}\label{subsec:efx-overview}
The two parts of Theorem~\ref{th:one} use different mechanisms. With full support every agent can be compensated directly in \(c\). With mixed support the agents \(\mathcal Z\) who ignore \(c\) must be compensated in other abundant goods. Each appendix opens with a roadmap of its stages; here we only explain the two ideas that drive the bounds.

\paragraph{Full support: a shifted grid removes the bid spacing.}
Work in coin units \(a_{iz}=v_{iz}/v_{ic}\). Two consecutive bids \(l<u\) on a column \(z\) can be separated in a weak-EF way by offering \(Q\) copies of \(z\) to the high bidders and \(\lceil Q(l+u)/2\rceil\) coins to the low ones, which yields a margin \(\Omega(Q(u-l))\) across the cut. Cutting every gap would require \(Q\) of order \(1/(u-l)\) for the smallest gap. Instead we cut only along a grid of width \(\delta=m/(128t)\) with a uniformly random shift. A gap is cut with probability \(\min\{1,(u-l)/\delta\}\), so over the \(r\le n\) distinct positive bids
\[
 \mathbb E_\theta\sum_{(l,u)\text{ cut}}\frac{1}{u-l}
 =\sum_{l,u\text{ consecutive}}\min\!\left\{\frac{1}{u-l},\frac{1}{\delta}\right\}
 \le\frac{r-1}{\delta},
\]
independently of the bid spacing and of the angles, and one of at most \(n\) deterministic shifts attains the mean. Agents in the same grid segments form a class and agree within \(\delta\) on every separated column. Every remaining batch is then sold for an integer number of coins plus a residual below two coins, measured in a nearly cheapest payment good of the buyer's class. Small trades inside each class reconcile these residuals, and an explicit ledger (Lemma~\ref{lem:full-ledger}) shows that the cut margins dominate every cross-class residual.

\paragraph{Mixed support: separated settlement.}
Coins cannot separate classes inside \(\mathcal Z\). Separation there must come from noncoin abundant goods, and this costs the angular factor \(1/\sqrt\gamma\) of the reference menus (Lemma~\ref{lem:ref-menu}). Either the abundant noncoin stocks can pay every agent of \(\mathcal Z\) more than the entire outside pool, or some \(i_0\in\mathcal Z\) values too little of them. In the second case, removing \(i_0\)'s types from the abundant set makes her a zero projection, and cheapest-good exchanges in the spirit of~\cite{charity} leave an outside pool that nobody in \(\mathcal Z\) envies (Lemma~\ref{lem:exchanges}). In both cases the positive valuers \(\mathcal P\) take the pool, \(\mathcal Z\) receives coordinatewise copies covering \(\mathcal P\)'s noncoin goods, the two populations are settled separately, and a final common coin payment to \(\mathcal P\) dominates every bounded \(\mathcal Z\)-bundle. The resulting stock order \(O(pqt(n+q^2)/(\eta^3\sqrt\gamma))\) tracks these stages directly: the \(q\) reference menus and covers require a base stock \(A=O((n+q^2)/(\eta\sqrt\gamma))\) per noncoin type, the outside pool and initial menu scale by \(t/\eta\) and \(q\) to an item bound \(D=O(qtA/\eta)\), converting \(D\) to coins adds \(1/\eta\), and paying all \(p\) agents in \(\mathcal P\) multiplies by \(p\). When \(p=1\), the sole positive valuer absorbs the pool, all noncoin tails and all coins, avoiding the \(qL\) conversion and giving the sharper bound.

\paragraph{Algorithmic distinction.}
The construction of Appendix~\ref{app:full-coin}, including the choice of the grid shift, takes polynomially many arithmetic operations in \(n\) and \(t\). The same holds for Case~1 of Appendix~\ref{app:mixed-coin}. Case~2 and the single-valuer bound (Subsection~\ref{subsec:mixed-single}) use the finite exchanges of Subsection~\ref{subsec:exchanges}, analogous to~\cite{charity}, and therefore establish existence rather than a polynomial-time algorithm.

The next two lemmas concern fixed outside inventories. They will also locate the possible unbounded exceptions for a prescribed type in Section~\ref{sec:space}.

\subsection{Separating the agents who can absorb the remainder}
\begin{lemma}\label{lem:slice}
Fix all stocks outside \(J\). Suppose the projections onto \(J\) have at least two nonzero row directions, or both a nonzero direction and a zero projection. If all stocks in \(J\) are sufficiently large there is a complete EFX allocation. All comparisons between distinct nonzero projected classes can be made strict EF.
\end{lemma}
\begin{proof}
Normalize each nonzero restricted row to a unit vector \(u_C\), rescaling the whole row accordingly. If there are zero-projection agents, give them a partial EFX allocation of the outside goods by the charity theorem. Denote the unassigned pool by \(F\). Without such agents, let \(F\) consist of all outside items. The zero-projection agents weakly prefer their own bundle to any subset of \(F\), even when abundant goods are added to that subset.

Choose a nonzero class \(A\) to take \(F\). In this class let \(h\) be its smallest positive abundant price. Give \(F\) to an agent who values the whole pool most in the normalized units, writing \(W\) for this value. Give each other member \(\lceil W/h\rceil\) copies of a good priced at \(h\). Nobody in the class envies the recipient, and any envy of another member is less than \(h\). Giving everyone in \(A\) the same additional bundle of positive-price abundant goods preserves EFX. The recipient remains unenvied, and each good that can be removed from any other bundle has value at least \(h\).

Next give every member of each nonzero class \(C\) the bundle \(\lfloor \lambda u_C\rfloor\) of abundant goods. This will enforce strict comparisons across classes once \(\lambda\) is chosen. From each remaining abundant stock distribute as many complete rounds as possible among its positive valuers. Members of each class now have identical additions supported on their common positive coordinates. An observer receives at least as much value from these rounds as anyone else because she received the full round share on every coordinate she values. Fewer than \(n\) copies of each type remain.

If zero-projection agents are present, give all these remainders to an unenvied agent among them, rotating cycles within that group first. Their comparisons with the pool persist when their own utilities improve. Their abundant remainders are bounded and their outside holdings are fixed in total.

Otherwise choose a second nonzero class \(B\ne A\) to absorb all remainders. Before distributing complete rounds, reserve \(m_B P\) copies of its cheapest positive abundant type, where \(m_B=|B|\), \(h_B\) is its price and \(P=\lceil n\norm{u_B}_1/h_B\rceil\). Distribute the positive-to-\(B\) remainders in \(B\) in any order. The spread in their values is at most \(n\norm{u_B}_1\). If a member is \(x\) above the minimum, give her \(P-\lfloor x/h_B\rfloor\) reserved copies. Each member is now in the same half-open value interval of width \(h_B\). Distribute the remaining reserve in full rounds and then one each to the lowest members. The resulting spread is at most \(h_B\) because an agent given a last copy previously had value at most that of any agent passed over. Each member receives at most \(2P\) reserve copies. Put all remainders valued at zero by \(B\) on a lowest bundle. Toward that bundle there is no envy within \(B\). Removal from any other bundle removes value at least \(h_B\). All other classes received identical bundles internally, except for the compensation already treated in \(A\).

It remains to choose \(\lambda\) and check the order of construction. Reserve quantities, compensation, outside goods and the per-type remainder bound are independent of \(\lambda\). In the units of an observer in \(C\), the separation margin against \(C'\ne C\) is at least \(\lambda(1-u_C\cdot u_{C'})-\norm{u_C}_1\). Against a zero projection the leading coefficient is \(1\). The rounds only increase these margins. Choose \(\lambda\) to dominate all bounded losses, then take the abundant stocks large enough to supply separation, compensation and reserves. This proves all cross-class comparisons.
\end{proof}

\subsection{Compensation when every projected row agrees}
Suppose all agents have the same nonzero normalized restricted row \(u\) on \(J\). Every abundant good now has positive price, since globally zero columns have been removed. Give each outside item to a highest bidder and use its winning bid as its price, after the same row normalization. Write \(P_a\) for the total price awarded to \(a\). Every observer values her own awarded goods at their price and other awarded goods at most at their price.

\begin{lemma}\label{lem:prices}
On this slice, sufficiently large stocks on \(J\) suffice for complete EFX if the group \(u\cdot\Z^J\) is dense in \(\R\).
\end{lemma}
\begin{proof}
Divide the abundant stock of each type as evenly as possible among all agents, so that beyond the common floor bundle each agent receives a zero-one bundle \(e_a\). Put \(s_a=P_a+u\cdot e_a\) and let \(\bar s\) be their mean. All outside winning bids are positive. Choose \(\varepsilon>0\) with \(2n\varepsilon\) below every positive abundant price and every outside winning bid, omitting the latter condition if the outside is empty. For \(n-1\) agents take integer abundant trades with values within \(\varepsilon\) of \(\bar s-s_a\), possible by density. The last trade is the negative of their sum. Its error is at most \((n-1)\varepsilon\), and aggregate stock is preserved. The priced wealth spread is below the price of any deletion. Only finitely many remainder bundles arise and the outside stocks are fixed, so the trades may be chosen in advance for each possibility. The common floor stocks eventually make them all nonnegative. Each observer values her own bundle at its priced wealth and other bundles at most at their priced wealth. Removing any good lowers the target's remaining priced wealth by more than the wealth spread, so the remainder is worth at most the observer's own bundle. This also covers outside goods worth zero to the observer.
\end{proof}

\subsection{Why prescribing the good changes the question}
\begin{proposition}\label{prop:coin}
Take any finite goods instance \(F\). Add \(nq+r\) copies of a good worth the same \(L>\max_a v_a(F)\) to everyone, where \(0\le r<n\). The enlarged instance has complete EFX exactly when some \(n-r\) of the agents can divide all of \(F\) with complete EFX.
\end{proposition}
\begin{proof}
Coin counts differ by at most one because deleting one coin from a bundle ahead by two would still leave more coin advantage than the value of all \(F\). The \(r\) high-count agents cannot hold an outside good, as deleting it would leave a full coin advantage over a low-count observer. Among the low-count agents, deleting an outside item now gives exactly the original tests. Conversely give a solution on \(F\) to the \(n-r\) low-count agents, \(q\) coins to everyone and one additional coin to each remaining agent. Low-count observers can remove the extra coin from a high-count bundle. High-count observers weakly prefer their own. Between low-count agents, removing a coin offsets any possible outside envy. This checks every deletion, including when \(r=0\).
\end{proof}
At multiples of \(n\), the equivalence recovers the original instance with the full population, however large \(q\) is. Thus an existence theorem for every designated common highest good would already give general additive EFX. This also explains the natural boundary in Theorem~\ref{th:one}(1): requiring every nonproportional nonzero column to reach bid one in coin units is precisely what prevents the abundant type from acting as a high-denomination coin whose sufficiency collapses to general EFX. (When \(F\) contains items valued at zero by some agents, forbidding a high-count agent from holding those items uses \(\mathrm{EFX}_0\); for strictly positive valuations on \(F\), \(\mathrm{EFX}_0\) and \(\mathrm{EFX}_+\) coincide.)

\subsection{A sharper bound when all types grow}
There is a different advantage to full abundance. We can enforce strict EF across distinct nonzero preference groups and obtain a bound independent of the number of types. Ignore globally indifferent agents here by giving them empty bundles. Normalize the nonzero rows to maximum coordinate one and let \(d_+\) be the number of their directions. For each group of size greater than one let \(w_i\) be its least positive unit value and put \(B_i=\lfloor 1/w_i\rfloor\). For a singleton put \(B_i=0\). Let \(B_0=\max_i B_i\) and use \(\sigma\) as in Section~\ref{sec:stable}.

\begin{theorem}\label{th:efx}
Set \(T=2B_0+2\) and \(U=1+(T+1)/\sigma\). If every type of positive demand has at least \(\lceil 2nd_+U\rceil+nB_0\) copies, complete EFX exists and agents in distinct nonzero groups strictly prefer their own bundles. In particular \(O(nd_+(1+B_0)/\sigma)\) copies per type suffice.
\end{theorem}
\begin{proof}
Construct separating bundles as in Lemma~\ref{lem:menu}, now on the unit grid. With reference group \(j\), project \(\nu_i\) onto \(\{y:\nu_j\cdot y\le0\}\) to get \(w\), and take \(x=(T+1)w/\norm{w}_2^2\). Its norm is at most \((T+1)/\sigma\) because \(\norm{\nu_i}_2\ge1\). Rounding at the box vertex loses at most one in utility. Hence each other group has a candidate of norm at most \(U\) worth at least \(T\) to it and at most zero to \(j\). The reference takes zero and the others take favorites. Sum these allocations over the reference groups, shift each coordinate by the same amount for everyone to make its minimum zero, then delete from each group's bundle its own zero-value goods. Deletions preserve the owner's utility and decrease competitors' valuations. The resulting bundles use at most \(2d_+U\) copies per person per type and give margin at least \(T\) across groups. If there is just one nonzero group use empty separating bundles.

For every nonsingleton group reserve \(n_i B_i\) copies of one type worth \(w_i\). From the remaining stocks agents take turns in a fixed cyclic order choosing a favorite positive good, retiring when none remains. To an observer \(a\), any other person's \((j+1)\)st pick was available at \(a\)'s \(j\)th turn, or was worth zero if \(a\) had retired. Pairing those picks leaves possible envy of at most one. Any item with a positive valuer has been picked by termination. In each group the utility spread from these turns is therefore at most one. Distribute the reserve exactly as in the proof of Lemma~\ref{lem:slice}, using \(B_i-\lfloor x/w_i\rfloor\) initially for someone \(x\) above the group minimum. The final spread is at most \(w_i\) and each person receives at most \(2B_i\) reserve copies. All goods held are positive to their holder's group, so deletion suffices within each group. Between groups the margin is at least \(T-1-2B_0=1\). Globally valueless items can now go to a lowest member of any nonzero group, whom nobody strictly envies. If all rows vanish, every allocation is EF.
\end{proof}

\section{The entire inventory space}\label{sec:space}
We now step back to the global geometry of feasible inventories in \(\N^t\), bringing together the arithmetic rigidity of EF and the abundance constructions for EFX. A set \(H\) suffices exactly when, beyond some threshold on its stocks, every inventory is feasible. For EF a finite list of minimal inventories in each residue class modulo \(n\) describes the entire feasible set. For EFX, our single-type and projection constructions localize every unbounded family of exceptions to a single integer-multiple full-support class, yielding semilinearity even for irrational valuations and a finite unit-coin test for any prescribed full-support type or set.

\subsection{Exact envy-freeness from a finite basis}
\begin{theorem}\label{th:basis}
For any fixed signed real valuations there is a finite set \(\mathcal B\) such that the EF inventories are exactly
\[
                  \bigcup_{\beta\in\mathcal B}(\beta+n\N^t).
\]
Take as \(\mathcal B\) the coordinatewise minimal feasible points \emph{within each residue modulo \(n\)}. For valuations given in a common real algebraic number field this basis and a witnessing allocation at every basis point can be computed. At any inventory,
\[
             D(k)=\min_{\beta\in\mathcal B:\,\beta\le k}
                     \sum_z ((k_z-\beta_z)\bmod n).
\]
\end{theorem}
Indeed, giving every person the same bundle preserves EF. Within each residue, feasible points are therefore upward closed under increments in \(n\N^t\). Dickson's lemma gives a finite minimal basis because any infinite sequence in \(\N^t\) has a coordinatewise nondecreasing subsequence, by extracting one successively for each coordinate. For a fixed \(\beta\le k\) the largest available increment in that orthant gives every agent \(\lfloor(k-\beta)/n\rfloor\). Comparing the resulting discards over the finitely many orthants proves the formula. Zero stock supplies at least one candidate. To compute the basis we still need to recognize an \emph{empty} slice. Simply testing larger inventories would not terminate on one.

\begin{lemma}\label{lem:local}
Fix free types \(H\) and outside types \(F=[t]\setminus H\). In a tentative allocation allow signed integer bundles on \(H\), keep all bundles on \(F\) nonnegative, and require their totals to be the prescribed stocks. Impose the following two sets of comparisons.
\begin{enumerate}
\item all within-class EF comparisons in each nonzero projected class, including the outside utilities, and
\item every comparison made by an agent in \(Z_H\), using her outside utility.
\end{enumerate}
Once all \(H\)-stocks exceed a threshold depending only on the profile and \(H\), the existence of such an allocation is equivalent to complete EF. Furthermore, given an outside stock and a residue on \(H\) modulo \(n\), this signed test decides existence \emph{somewhere} on that slice and residue. For algebraic input it is effective.
\end{lemma}
\begin{proof}
Necessity is immediate. By common translation on \(H\) reduce its signed total to a residue in \(\{0,\dots,n-1\}^H\). For each fixed full residue modulo \(n\), the outside stocks passing the signed test are upward closed in their residue because an outside round can be added to everyone. Choose one witness for each of their finitely many minima. For each agent let \(u_a\) be her unit projected direction or zero if she belongs to \(Z_H\). Add to that agent's abundant bundle the vector
\[
       n\lfloor L u_a\rfloor-\sum_b\lfloor L u_b\rfloor .
\]
The change has total zero, is identical within projected classes, and is invisible to \(Z_H\). The normalized margin of a nonzero observer over a different class increases by \(nL(1-u_a\cdot u_b)+O(1)\). Choose \(L\) to obtain strict cross-class inequalities for the witness, then restore the common outside rounds. Finally common translation on \(H\) gives the requested total. A single stock threshold makes all coordinates nonnegative because there are only finitely many witnesses. With fixed outside stocks the same adjustment turns any signed witness into a genuine allocation somewhere on its residue. For \(H=\varnothing\) all comparisons are already in the test.

For effectiveness, enumerate the allocations \(f_a\) of the fixed outside stock and discard those failing a comparison from \(Z_H\). Enumerate each individual's abundant residues \(\rho_a\bmod n\) whose sum has the required residue. In each nonzero projected class \(C\), choose a type \(z\in H\) with nonzero price. Divide each member's whole row \(v_a\) by \(\lvert v_{az}\rvert\). The projected rows are positive multiples of one another, so they now coincide on \(H\), with pivot value \(+1\) or \(-1\) according to its original sign. This positive rescaling preserves each agent's EF comparisons. Write \(u_C\) for the common restricted row and \(w_a\) for the rescaled outside row. Define
\[
 \xi_a=u_C\cdot\rho_a,\qquad c_{ab}=w_a(f_a)-w_a(f_b),
 \qquad \Gamma_C=u_C\cdot\Z^H .
\]
The remaining problem, independently for each class, is to find abundant utilities \(y_a\) such that
\begin{equation}\label{eq:diff}
       y_b-y_a\le c_{ab},\qquad y_a\in\xi_a+n\Gamma_C .
\end{equation}
Indeed every member of the coset lifts to a bundle of the required residue. Zero projections can take any such representatives. A common integer translation corrects the total.

A nonzero finitely generated subgroup of \(\R\) is cyclic discrete or dense. For the dichotomy, the infimum of its positive elements, if positive, must be attained (two sufficiently close distinct elements would contradict the infimum). Division with remainder then gives a generator. If the infimum is zero, multiples of arbitrarily small positive elements hit every open interval. In the discrete case \(\Gamma_C=\lambda\Z\), substitute \(y_a=\xi_a+n\lambda m_a\). Give the edge \(a\to b\) weight \(\lfloor(c_{ab}-\xi_b+\xi_a)/(n\lambda)\rfloor\). These integer difference constraints are feasible exactly when there is no negative cycle, in which case shortest paths from a source give integer potentials.

In the dense case check first for a negative cycle with weights \(c_{ab}\). In its absence let \(d_{ab}\) be the shortest-path distance in this complete directed graph. The relation \(a\sim b\) given by \(d_{ab}+d_{ba}=0\) is an equivalence relation by the triangle inequalities. Every feasible real potential has \(y_b-y_a=d_{ab}\) on such a pair. Check
\[
                  d_{ab}-\xi_b+\xi_a\in n\Gamma_C
                  \quad\text{for }a\sim b.
\]
For sufficiency, average the shortest-path potentials obtained by taking each possible starting vertex. On every edge between distinct blocks, the potential from its head \(b\) has difference \(-d_{ba}<d_{ab}\le c_{ab}\), so the average has strict slack. Shift each block by a sufficiently small constant so that one representative lies in its prescribed dense coset. All interblock inequalities survive, and the checked differences put all other vertices into their cosets. This solves~\eqref{eq:diff}. In a given power basis, rational rank and membership in these finitely generated additive groups reduce to rational or integer linear algebra. Shortest-path lengths and comparison signs are computed exactly in the field.
\end{proof}

To finish the algorithm in Theorem~\ref{th:basis}, fix a full residue and some coordinate values in it. Use Lemma~\ref{lem:local} to decide whether the slice contains any feasible point. If it does, search along the diagonal that increases each free coordinate from its least residue by the same multiple of \(n\). It eventually dominates a feasible point in the residue. At the first success \(\beta\), store a witness by finite enumeration. Everything in its orthant is covered. Any point outside this orthant has some free coordinate smaller than \(\beta\)'s. Fix that coordinate in turn to each of its finitely many such values, and recurse. The number of free coordinates decreases. Removing dominated points within each residue gives exactly the minimal basis.

\subsection{Where an unbounded EFX exception could occur}
We return to nonnegative valuations. For rational values the EFX inequalities can be expressed directly in integer arithmetic after clearing denominators. For real values a projection of integer bundles subject to irrational inequalities need not have a periodic description. We use the allocation constructions to localize the only slices that require an arithmetic test.

\begin{theorem}\label{th:semi}
For every fixed nonnegative real valuation matrix, the complete EFX inventories and their complement are semilinear. Suppress globally valueless types. Along any sequence of infeasible inventories in which every coordinate is constant or tends to infinity and at least one tends to infinity, the growing columns are positive integer multiples of one of those growing columns, which has full support.
\end{theorem}
Here semilinear means a finite union of sets of the form \(\beta+\sum_j\N p_j\) with integer nonnegative base and period vectors. Equivalently these are the sets definable in Presburger arithmetic, the first-order theory of addition and order on \(\N\)~\cite{gs}.

\paragraph{Proof of localization in Theorem~\ref{th:semi}.}
A zero row makes every inventory feasible, as observed in Section~\ref{sec:one}. Otherwise take the set \(J\) of growing types along the specified sequence. A mixed-support column is excluded by Theorem~\ref{th:one}. Two nonproportional full-support columns produce at least two projected row directions, so are excluded by Lemma~\ref{lem:slice}. If the full-support columns are proportional but some ratio is irrational, the common restricted price group is dense after row normalization. Lemma~\ref{lem:prices} again gives EFX at sufficiently large stocks. The remaining columns are rational multiples of a single one. Rescale each row so their common prices are relatively prime positive integers \(m_z\), \(z\in J\).

We claim that some \(m_z=1\). Otherwise give all fixed outside goods \(F\) to a highest bidder for the whole pool, say \(a_*\). Set \(d_*=\lceil v_{a_*}(F)\rceil\), \(V=\sum_{z\in J}m_z k_z\), and write \(V+d_*=nq+r\), \(0\le r<n\). Give \(a_*\) abundant wealth \(q-d_*\), every other agent \(q\), and \(r\) distinct other agents one more unit of wealth each. Every other agent weakly prefers her own bundle to that of \(a_*\). In the reverse direction the gap is less than two, and deleting any good held by a competing agent removes value at least two. Comparisons among the other agents have gap at most one.

These wealth targets can be delivered using the actual goods. First divide each abundant stock as evenly as possible. The errors in the individual targets relative to this division are integers, bounded independently of \(k_J\), with sum zero. Indeed both the targets and the divided wealths are within a constant of \(V/n\). Choose \(b\in\Z^J\) with \(\sum_z m_z b_z=1\) by B\'ezout's identity. For each agent add her signed wealth error times \(b\). The aggregate inventory is unchanged, the wealths are exact, and every original share in every growing coordinate tends to infinity, so all final shares are nonnegative. This contradicts infeasibility and proves the localization assertion.

\subsection{An exact integer test on the remaining slices}
For the finite description we need a uniform consequence of localization. Call two full-support columns equivalent when they are positive rational multiples of one another. There exists \(M_{\rm loc}\) such that in every infeasible inventory all coordinates at least \(M_{\rm loc}\) lie in one such class, if any are that large. Otherwise take violating inventories at thresholds tending to infinity. Some mixed-support column or some pair of inequivalent full-support columns must recur above those thresholds. Extract a subsequence on which each coordinate is fixed or tends to infinity, contradicting the localization just proved.

Fix one class \(J\) and fix all stocks outside \(J\) below \(M_{\rm loc}\). As above normalize its prices to relatively prime positive integers \(m_z\), and write \(F\) for the outside multiset. We give a test valid for every \(k_J\), including small stocks. Set
\[
       V=\sum_{z\in J}m_z k_z,\quad
       W=\max_a v_a(F),\quad K=\lfloor W+\max_{z\in J}m_z\rfloor .
\]
Enumerate an assignment of \(F\) to bundles \(F_a\), and integers \(e_a\in[-K,K]\) with \(e_1=0\). They represent each person's abundant wealth relative to agent one's. Indeed the EFX difference between largest and smallest abundant wealth is at most \(W+\max_z m_z\), as one sees by deleting an abundant item from a wealthiest bundle and comparing from a poorest agent. If there is no abundant item in that bundle all abundant wealths vanish. Conservation fixes the candidate abundant wealths
\[
                  y_a=(V-\textstyle\sum_b e_b)/n+e_a .
\]
Require all \(y_a\) to be nonnegative integers. Define
\[
 E_{ab}=e_b-e_a+v_a(F_b)-v_a(F_a),\qquad
 \tau_b=\left\lceil\max_a E_{ab}\right\rceil .
\]
For every outside good \(h\in F_b\) check \(E_{ab}\le v_a(h)\) for every \(a\). Every abundant item that goes to \(b\) must have denomination at least \(\tau_b\). These are all the EFX tests, conditional on the proposed wealths.

To test exact delivery introduce nonnegative integer variables \(x_{az}\) for the abundant holdings. The necessary and sufficient conditions, in addition to the fixed outside deletion checks, are
\[
 \sum_a x_{az}=k_z,\qquad
 n\sum_{z\in J}m_z x_{az}=V-\sum_b e_b+ne_a,\qquad
 x_{az}=0\ \text{if }m_z<\tau_a .
\]
The first two equations enforce inventory conservation and the prescribed wealths; the last is exactly the abundant-item deletion condition. For each enumerated choice the existence of such integers is a Presburger formula in the variable inventories. Real values enter only the fixed comparisons and integer cutoffs. Taking the finite disjunction over the choices defines feasibility on the slice. The bounded box is finite, and outside it all possible exceptions lie on the finitely many slices just tested. Finite Boolean combinations give a Presburger definition of both the feasible set and its complement, proving Theorem~\ref{th:semi}. Globally valueless coordinates can vary freely.

For real algebraic input this description can also be obtained effectively. For every mixed-support singleton or inequivalent positive pair, consider in decreasing size the supersets \(J\) containing it. On a fixed outside slice the proof of Lemma~\ref{lem:slice} or Lemma~\ref{lem:prices} yields a computable threshold. Enumerate the outside allocations and find the finitely many dense-group trades needed at the chosen precision by integer enumeration with exact comparisons. For a uniform threshold on \(J\), first compute those on all strict supersets. Once one outside coordinate reaches their maximum the corresponding superset applies. Below that maximum only finitely many outside stocks require a slice calculation. Induction gives \(M_{\rm loc}\), after which the displayed tests are finite. For arbitrary fixed real coefficients the semilinearity assertion is structural.

\subsection{Which single types suffice for EFX?}\label{sec:coin-test}
Suppress globally valueless types (which can always be omitted or placed on an unenvied bundle; a globally valueless prescribed type is noted at the end of the subsection). Mixed-support columns suffice by Theorem~\ref{th:one}. Fix a full-support column \(c\), and let \(C\) consist of its positive rational column multiples. We first bound the stocks outside \(C\) in any failing sequence with \(k_c\to\infty\). Use the parameters \(\eta,\gamma\) from Section~\ref{sec:one}, put \(b=\lceil1/\eta\rceil\), and take
\[
 R=\left\lceil64n(n+b)/\sqrt\gamma\right\rceil .
\]
Suppose some nonproportional stock is at least \(R\) and \(k_c\ge R+n\lceil tR/\eta\rceil\). Then \(J=\{z:k_z\ge R\}\) contains \(c\) and has at least two nonzero projected classes, with no zero projections. To allocate \(J\) on top of the outside inventory \(F\), we invoke three shared geometric tools proved in Subsection~\ref{subsec:mixed-tools} of Appendix~\ref{app:mixed-coin}, parameterized by \(\Phi(T)=\lceil\sqrt2(T+1)/\sqrt\gamma\rceil\): Lemma~\ref{lem:positive-additions} (common positive additions preserve EFX within a class), Lemma~\ref{lem:ref-menu} (nonnegative interclass separation of margin \(T\) at per-type cost at most \(2n\Phi(T)\)), and Lemma~\ref{lem:residue-alloc} (congruence-preserving residue allocation on a class at per-type cost at most \(2n(b+2n+\Phi(n+1))\)). Give the whole outside inventory \(F\) to an agent \(w\) maximizing \(v_i(F)/v_i(c)\), and pay its winning bid rounded down in coins to each nonwinner. There are fewer than \(tR\) outside items, so the extra coin stock pays these faces. Give each nonwinner in the winner's class enough copies of its cheapest positive type to cover the fractional part of the bid, at most \(b\) copies each, and apply the reference-menu separation of Lemma~\ref{lem:ref-menu} at margin \(b+1\) for this class. Its members now satisfy EFX under common positive additions (Lemma~\ref{lem:positive-additions}) and every cross-class comparison is weak EF. Any other class has identical positive-price holdings and can absorb the remainders modulo the numbers of positive valuers by Lemma~\ref{lem:residue-alloc} (with \(m=n\)). The total base stock required per type is at most
\[
 nb+2n\Phi(b+1)+2n\bigl(b+2n+\Phi(n+1)\bigr)\le R .
\]
Distributing the remaining stocks in full rounds among each type's positive valuers yields complete EFX. This argument applies to any full-support \(c\). Hence if every column proportional to \(c\) has rational ratio, \(D=R\) bounds all outside stocks strictly along a failing sequence, eventually.

For an irrational column multiple \(z=\alpha_z c\), the following two-coordinate bound suffices. Normalize \(c\) to price one. Give every nonproportional item to a highest bidder at her bid, and divide every proportional type as evenly as possible. With fewer than \(R\) copies of each nonproportional type, the priced wealth spread is at most \(T=t(R+1)/\eta\) because common floors cancel and each single price is at most \(1/\eta\). Choose integers \(u,v\) with \(0<\beta=u+v\alpha_z<\eta/(2n)\), by density. For each of the first \(n-1\) agents round her wealth deficit from the mean to the nearest multiple of \(\beta\) and pay it with the signed trade \((u,v)\) in \(c,z\). Use the negative total trade for the last agent. The final spread is below \(\eta\), which is at most every winning bid and proportional price. The deletion check of Lemma~\ref{lem:prices} gives EFX. Each coordinate of each trade has magnitude at most \(E_z=(n-1)\lceil T/\beta\rceil\max(|u|,|v|)\), so \(k_c,k_z\ge n E_z\) supply all trades. We may therefore take \(D=\max(\{R\}\cup\{nE_z:\alpha_z\text{ irrational}\})\). This uses only one pair of trading coordinates at a time.

Test each \(g\in C\) for which the column of \(c\) is a positive integer multiple of the column of \(g\), including \(g=c\). Rescale the rows to make \(g\) worth one. Type \(z\in C\) then has common price \(p_z/q_z\) in lowest terms. Test the finite family of multisets \(F\) satisfying
\[
      0\le F_z<D\quad(z\notin C),\qquad
      0\le F_z<q_z\quad(z\in C).
\]
In particular \(F\) contains no copies of an integer-priced type in \(C\).
For each \(F\), put \(W=\max_a v_a(F)\) in the new units and
\(K_0=n(\lfloor W+1\rfloor+1)\).

\begin{theorem}\label{th:singleton-test}
The prescribed type \(c\) suffices if and only if, for every such \(g,F\) and every \(0\le r<n\), the inventory consisting of \(F\) and \(K_0+r\) copies of \(g\) admits complete EFX. A failed test gives infeasible inventories with \(k_c\to\infty\) in which only \(c\) and possibly \(g\) grow.
\end{theorem}
\begin{proof}
With only \(F\) and unit coins, the coin counts of two agents in an EFX allocation differ by at most \(W+1\), by deleting a coin from a richest coin holder. At any total \(K\ge K_0\) everyone therefore holds a coin. Adding the same number of coins to every bundle, or removing them while every bundle still holds one, preserves all deletion tests. Equivalently, keep the relative coin counts and translate them to the new total. At any total at least \(K_0\) their minimum is at least one. Feasibility thus depends only on \(K\bmod n\) in this range.

Suppose a unit-type test with outside pool \(F\) and residue \(r\) fails. We use the following amplification, also for prescribed sets. Choose any collection of other integer-priced types (none occurs in \(F\)), give each stock \(nj\), and let their total common wealth be \(S_j\). Let \(d\) be the maximum denomination, including the unit \(g\). Take \(k_g\ge\max\{nj,K_0\}\), congruent to \(r\) modulo \(n\), with \(k_g>(n-1)(S_j+W+d)\). In any EFX allocation the common wealths have range at most \(W+d\), by deleting a common good from a wealthiest bundle. Thus the least common wealth is at least \((k_g+S_j-(n-1)(W+d))/n>S_j\). Every bundle contains a physical \(g\). Replacing the other integer-priced goods by their value in units preserves every bundle value and all deletion tests, since unit deletion was already available in every bundle. The result has \(F\) and at least \(K_0\) unit coins in the failing residue, a contradiction. For a failed test of \(c\), choose only \(c\) as the extra type if \(g\ne c\), and none otherwise. This gives the required failing sequence.

Conversely, if \(c\) does not suffice, extract a failing sequence with \(k_c\to\infty\), each coordinate fixed or growing. By Theorem~\ref{th:semi} one growing column \(g\) is an integer unit for all the growing columns, including \(c\). The outside stocks of \(C\) are below \(D\) eventually. From each fixed stock in \(C\) keep its remainder modulo \(q_z\) in \(F\). Group the rest of that stock into packets of \(q_z\) items, each of integral price \(p_z\). Their total wealth is fixed along the sequence. All growing items also have integral prices.

Replace the packets and the growing inventory by their value \(V\) in unit coins. If every test passes, the resulting \(F\) and \(V\) coins have EFX for all sufficiently large terms. Rotate envy cycles to obtain an unenvied bundle. Write \(y_a\) for the coin targets. All are \(V/n+O(1)\). Deliver all fixed packets to the unenvied bundle and divide each growing type other than \(g\) as evenly as possible. Fill each agent's remaining target with actual copies of \(g\). Each balance is \(k_g/n+O(1)\), since packet wealth is fixed and each growing type contributes at most one copy of rounding error per agent. The balances are eventually nonnegative and sum to \(k_g\). All bundle values to all observers are unchanged. Deleting a growing item removes at least one coin's value. Deleting any item in a packet is safe because its bundle was unenvied. Old deletions in \(F\) still pass. This contradicts failure.
\end{proof}
In particular, if a full-support type suffices, every type whose column divides it by a positive integer factor also suffices. Indeed, any failed unit test for the divisor yields the same failing residue for its multiple by the construction above, regardless of the box used to find that test.

For rational input Lemma~\ref{lem:minor-angle} bounds \(R\) directly from the matrix entries. For each candidate \(g\), there are \(D^{t-|C|}\prod_{z\in C}q_z\) choices of \(F\), with the denominators taken in units of \(g\), and \(n\) coin residues to test. For fixed \(F\) and \(K=K_0+r\), exhaustive allocation search has
\[
 \binom{K+n-1}{n-1}\prod_z\binom{F_z+n-1}{n-1}
\]
candidates, each requiring \(O(n^2t)\) exact arithmetic operations and comparisons, including zero-value deletions. This gives a finite procedure, without a polynomial bound in the binary input length for the enumeration. For algebraic input, rational ratios are decidable and the two-coordinate trades for \(D\) can be found by integer enumeration. A globally valueless prescribed type suffices exactly when the reduced profile has EFX at every stock, since its copies can be deleted or placed on an unenvied bundle. This last condition is decidable for algebraic profiles by Theorem~\ref{th:semi}.

\begin{corollary}[Prescribed sets of abundant types]\label{cor:efx-prescribed}
Suppress globally valueless types, and let \(H\ne\varnothing\). Then \(H\) suffices for complete EFX if and only if every full-support type \(g\) satisfying
\[
       v_{\cdot h}\in\Z_{>0}v_{\cdot g}\qquad(h\in H)
\]
itself suffices. For real algebraic valuations, sufficiency of any prescribed set is decidable; when it holds, the least common stock threshold for that set is computable.
\end{corollary}
\begin{proof}
If \(H\) does not suffice, choose infeasible inventories with every \(H\)-stock tending to infinity, and pass to a subsequence on which each coordinate is fixed or tends to infinity. The localization assertion of Theorem~\ref{th:semi} supplies a growing full-support type \(g\) whose column divides every growing column by a positive integer factor. It divides every column in \(H\), and the same sequence shows that \(g\) does not suffice.

Conversely, if such a \(g\) does not suffice, Theorem~\ref{th:singleton-test} gives a failed unit test for a type \(u\) dividing \(g\). In units of \(u\), all types in \(H\) have integer denominations and none occurs in the test's fixed pool. Apply the amplification in that theorem's proof to \(H\setminus\{u\}\) with unit \(u\). All stocks of \(H\) tend to infinity while EFX fails.

For algebraic input the finitely many singleton tests are effective. If deleting globally valueless types leaves an empty set, sufficiency means feasibility at every inventory, decidable by Theorem~\ref{th:semi}. Once a set is known to suffice, test \(M=0,1,\ldots\) using the effective Presburger description to decide whether any infeasible inventory has all its selected stocks at least \(M\). The first passing value is its least common threshold.
\end{proof}
Within a full-support positive rational proportionality class, write \(v_{\cdot z}=a_z w\) with positive integers \(a_z\). For \(H\) contained in this class, the singleton types to test are exactly those whose denominations divide \(\gcd_{h\in H}a_h\). As in Theorem~\ref{th:singleton-test}, the procedures in Theorem~\ref{th:semi} and Corollary~\ref{cor:efx-prescribed} establish effective decidability and computability rather than polynomial-time bounds.

Finally, note that Theorems~\ref{th:semi} and~\ref{th:singleton-test} and Corollary~\ref{cor:efx-prescribed} also hold verbatim under \(\mathrm{EFX}_+\) (restricting deletion to items positively valued by the observer). Every \(\mathrm{EFX}_0\) allocation is \(\mathrm{EFX}_+\), so localization and all bounding constructions carry over unchanged; on the remaining full-support proportionality slices every abundant type has strictly positive value to every agent, so restricting the fixed outside deletion checks in Section~\ref{sec:space} to \(h\in F_b\) with \(v_a(h)>0\) preserves both the Presburger description and the finite unit-coin reduction (globally valueless types can be omitted or assigned arbitrarily under \(\mathrm{EFX}_+\)).

\section*{Concluding remarks and open problems}
Viewed across all three layers of our analysis, exact EF and EFX exhibit opposite behavior under stock replenishment: EF is controlled by rigid integer-trade lattices that can force all \(t\) types to be abundant even for five agents, whereas EFX's single-good deletion buffer makes one suitably chosen type universally sufficient and confines every unbounded obstruction---even for irrational valuations---to a single integer-denomination proportionality class. Several natural questions remain open.
\begin{enumerate}
\item \emph{Lower bounds and tighter thresholds for single-type EFX.} While our EF stock thresholds match worst-case lower bounds in both the geometric regime (Theorem~\ref{th:div}) and the rational arithmetic regime (Theorem~\ref{th:sharp}), we do not know how tight the polynomial single-type EFX bounds of Theorem~\ref{th:one} are. In particular, can the dependence on \(n\), \(t\) and \(1/\eta\) in the full-support bound \(O(n^3t^2/\eta^2)\) be substantially improved, and can the angular factor \(1/\sqrt\gamma\) in the mixed-support bound be removed or shown necessary?
\item \emph{Complexity of testing EFX sufficiency.} For rational valuations, testing whether a given set \(H\) is EF-sufficient takes polynomial time (Proposition~\ref{prop:selection}). For EFX, Theorem~\ref{th:singleton-test} and Corollary~\ref{cor:efx-prescribed} show decidability via a finite unit-coin reduction, but the enumeration size is exponential. Determining the exact complexity of deciding whether a prescribed full-support type \(c\) is EFX-sufficient (even for integer valuations) remains open.
\item \emph{Complete EFX at unrestricted stocks.} As highlighted by Proposition~\ref{prop:coin}, deciding whether every full-support type suffices is closely tied to the general additive EFX existence problem at unrestricted stocks, even for three types of goods~\cite{gmv}. Our localization in Theorem~\ref{th:semi} shows that any unbounded family of counterexamples for a fixed valuation profile must grow only within a single common-ratio integer class; understanding the finite unit-coin tests in Theorem~\ref{th:singleton-test} may shed further light on general existence.
\end{enumerate}

\appendix
\section{A dimension-free threshold for rational rows}\label{app:arithmetic}
Assume first that all rows are nonzero and rational up to positive scaling. Normalize each to a primitive integer vector $w_i$, and write $V=\max_i\norm{w_i}_\infty$. For $m\ge1$ let $\omega(m)$ count distinct prime divisors, including $\omega(1)=0$.
\begin{theorem}\label{th:rational}
Put
\[
 q=\gcd\bigl(g,\ w_{1a}w_{ib}-w_{1b}w_{ia}:
            1\le i\le d,\ 1\le a<b\le t\bigr),
 \qquad
 M_{\rm rat}=M_0+4nV\min\{d,1+\omega(g/q)\}.
\]
If $\min_z k_z\ge M_{\rm rat}$, complete envy-free allocation is equivalent to the single congruence $w_1\cdot k\equiv0\bmod q$. If $k_z\ge M_{\rm rat}+q/\gcd(q,w_{1z})-1$ for every $z$, in particular if $\min_z k_z\ge M_{\rm rat}+q-1$, the minimum discard equals the distance from zero to $w_1\cdot k$ in $\Z/q$ with steps $w_{1z}$, and is at most $q-1$. When $g=1$ the term after $M_0$ can be omitted. If a group values every item at zero then $Q=0$ and $M_0+n$ suffices.
\end{theorem}

\begin{lemma}\label{lem:height}
If $w$ is a primitive integer row, the infinity-norm covering radius of $\ker_{\Z} w$ in $w^\perp$ is at most $\norm{w}_\infty$.
\end{lemma}
\begin{proof}
Let $B=\norm{w}_\infty\ge1$ and take $x\in w^\perp$. In the box from $\lfloor x\rfloor$ to $\lceil x\rceil$, follow a coordinate edge path from the corner of least $w$-value to the corner of greatest $w$-value, increasing the value monotonically. Successive values differ by at most $B$. A vertex $y$ therefore has $|w\cdot y|\le B/2$ and $\norm{x-y}_\infty\le1$.

Choose a pivot coordinate of magnitude $B$. The other entries generate $\Z/B$, so the residue $-w\cdot y$ can be reached by a directed path of length at most $B-1$. Its multiplicities supply an off-pivot correction of total size at most $B-1$. The remaining discrepancy is an integer multiple of $B$ of absolute value at most $B(B-1)+B/2$. It takes at most $B-1$ pivot units in absolute value to remove it. The final error in each coordinate is at most $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rational}]
Modulo $g$, the functional $w_1$ maps onto $\Z/g$ with kernel $\overline L_1$. To see the kernel claim, choose $u$ with $w_1\cdot u=1$. If $w_1\cdot x$ is a multiple of $g$, then $x-(w_1\cdot x)u$ lies in $L_1$ and represents $x$ modulo $g$.

For $i\ge2$ the image $w_1(L_i)$ is generated by the minors displayed in the theorem. Indeed, write $w_i\cdot c=1$. For every $x\in L_i$ we have the integer expansion
\[
 x=\sum_{a,b}x_a c_b(w_{ib}e_a-w_{ia}e_b).
\]
Each summand direction is neutral to $i$. Its $w_1$-value is the corresponding minor. Thus $Q$ is cyclic of order $q$ and the obstruction has the asserted form.

For each prime $p$ dividing $g/q$, some group's image attains the minimum $p$-adic valuation of the minors, which is strictly less than the valuation of $g$. Select one such group per prime, together with group $1$. The gcd of $g$ and the selected images is still $q$ (for the other primes the factor already comes from $g$). Since the whole kernel of $w_1$ modulo $g$ is supplied by group $1$, the selected groups generate all compatible residues. Their number is at most $\min\{d,1+\omega(g/q)\}$. Lemmas~\ref{lem:balanced} and~\ref{lem:height} give the claimed threshold. The directed distance in $\Z/q$ is at most $q-1$ because the item steps generate the group. Finally, if some row is zero, give its first $g$ members zero-one bundles whose sum represents the desired coordinate residues. The rest of that group take its first bundle, and each other group takes a favorite. This uses at most $n$ copies per type.
\end{proof}

The occurrence of several prime factors reflects a restriction imposed by envy. Different primes can force different groups to use nonidentical bundles. With two positively valued goods, envy-freeness then orders those groups' bundles along the first coordinate, and their required ranges add up.
\begin{theorem}\label{th:sharp}
For every $d\ge2$, choose $g$ to be the product of $d$ distinct primes and take $n=gd$ agents in $d$ equally large groups. For arbitrarily large $V$, there are primitive positive integer valuations for two goods with height $V$, minimum angle $\Theta(1/d)$ and $q=1$, and an infeasible inventory with each coordinate $\Omega(ndV)$. Thus the order of the arithmetic term in Theorem~\ref{th:rational} is attained even for two goods.
\end{theorem}
\begin{proof}
Write $g=\prod_i p_i$ and take a prime $V>12dg$. Set $w_i=(V,B_i)$. In the interval
\[
 [V(1/3+i/(3d)),\,V(1/3+i/(3d))+g)
\]
choose an integer $B_i$ that is $1\bmod p_i$ and $0\bmod p_j$ for every $j\ne i$. The Chinese remainder theorem supplies it. Then $V/3\le B_i<V$, so every row is primitive. Consecutive slopes increase by at least $1/(4d)$, and $\arctan$ has derivative at least $1/2$ on this range. Their overall angular range is bounded, hence the minimum angle is $\Theta(1/d)$. For each $p_i$, the row $w_i$ and any other row are independent modulo $p_i$. In particular at least one minor involving row $1$ is nonzero modulo $p_i$, and $q=1$.

Take $k_1\equiv1\bmod g$. For $j\ne i$, equality of $w_j$-values inside group $j$ forces its members' first coordinates to agree modulo $p_i$. That group's contribution to $k_1$ is therefore zero modulo $p_i$. Group $i$ has to use distinct bundles, since $p_i\nmid k_1$. Its first coordinates span at least $B_i$, by primitivity of $(V,B_i)$.

For $i<j$, compare any bundle $(x_i,y_i)$ of group $i$ to any $(x_j,y_j)$ of group $j$ in both directions. The comparisons give
\[
 B_j(y_j-y_i)\ \ge\ V(x_i-x_j)\ \ge\ B_i(y_j-y_i).
\]
Since $B_j>B_i>0$, we get $x_i\ge x_j$. Consequently the least first coordinate in group $i$ is at least $\sum_{j>i} B_j$. The inventory must satisfy $k_1\ge gVd(d-1)/6$. Choose $k_1$ to be the largest integer below this bound congruent to $1\bmod g$, and set $k_2=k_1$. This is $\Omega(ndV)$. Here each kernel has infinity-norm covering radius $V/2$, and omitting any group loses the chosen residue modulo its prime. With $d,g$ fixed the geometric term in Theorem~\ref{th:rational} is independent of $V$.
\end{proof}

\section{Algorithms for stable envy-freeness and minimum disposal}\label{app:alg}
Bredereck et al.~\cite{bkkn} studied high-multiplicity allocation under the joint requirements of envy-freeness and Pareto efficiency. For additive utilities and unrestricted stocks, deciding whether zero deletions suffice already includes integer partition for two agents with identical valuations. For minimum disposal at large stocks, Theorem~\ref{th:main} reduces optimization to finding a shortest representative in $Q$. We first give an algorithm at arbitrary rational rank, then a construction for the sharper stock bound available for rational rows.

\subsection{Algorithms at arbitrary rational rank}
Suppose the valuations are given in the power basis of a common real number field $\Q(\theta)$. The input specifies a dense irreducible polynomial and a rational interval isolating its root $\theta$. Write the coefficients of each valuation row as a matrix, with one column per type, and clear denominators to obtain an integer matrix $A_i$. Then $L_i=\ker_{\Z} A_i$ and $r_i=\operatorname{rank}_{\Q} A_i$ is the rational rank of the row. Set $r=\min_i r_i$. Stocks are encoded in binary, and $L$ denotes the bit length of the input. Agents are listed explicitly unless we specify binary group sizes.

\begin{theorem}\label{th:rankalg}
For each group, compute an integer basis $B_i=(u_{i1},\ldots,u_{i,t-r_i})$ of $L_i$. Put
\[
 S_i=\max_z\sum_{j=1}^{t-r_i}|(u_{ij})_z|,\qquad
 M_B=M_0+n\sum_i S_i .
\]
For $\min_z k_z\ge M_B$, complete envy-free allocation can be decided in polynomial time and a feasible allocation constructed. For $\min_z k_z\ge M_B+g-1$, an optimal discard and an allocation attaining it can be computed in time
\[
 \min\{|Q|,\ g^t/|Q|\}\operatorname{poly}(L).
\]
Here $|Q|\le g^r$, and for a single group the bound is $g^{\min(r,t-r)}\operatorname{poly}(L)$. With binary group sizes the same time bounds hold when the output lists each distinct bundle in a group together with its multiplicity. Group $i$ uses at most $t-r_i+1$ distinct bundles.
\end{theorem}
\begin{proof}
Smith normal form with unimodular transformations gives the bases $B_i$ in polynomial bit complexity~\cite{kb}. Form the integer matrix
\[
 T=[gI_t\mid B_1\mid\cdots\mid B_d],\qquad
 UTV=[\operatorname{diag}(m_1,\ldots,m_t)\mid0].
\]
Its columns generate $\Lambda$. The class of $k$ has coordinates $(Uk)_j\bmod m_j$, and for $k\in\Lambda$ the same transformations express $k$ as an integer combination of the columns of $T$.

We first construct a complete allocation for any such $k$ above $M_B$. Write $k\equiv\sum_i B_i c_i\pmod g$, reducing each coefficient $c_{ij}$ to $\{0,\ldots,g-1\}$. For group $i$ form the $g$ bundles
\[
 p_\ell=\sum_{j:\ c_{ij}\ge\ell}u_{ij},\qquad 1\le\ell\le g .
\]
Each is neutral to $i$, their sum is $B_ic_i$, and their range in every coordinate is at most $S_i$. Give one to each of $g$ members of group $i$. Its other members take $p_g=0$, and each other group takes a favorite from this menu. The allocation is envy-free and its inventory is congruent to $B_ic_i$ modulo $g$. Subtracting the coordinatewise minimum of the menu from every bundle preserves both properties and limits consumption to $nS_i$ per type. Sum these allocations over $i$. The remaining inventory is divisible by $g$ and has at least $M_0$ of each type, so Theorem~\ref{th:div} allocates it with one further bundle per group.

Sorting the $c_{ij}$ gives the multiplicities of at most $t-r_i+1$ distinct menu entries, even for binary $g$. Only the menu for group $i$ assigns distinct bundles within that group, so the same bound holds in the final allocation. In Theorem~\ref{th:div} the largest outstanding factor coprime to an anchor weight can be found by repeated gcd and division. One pass over the groups exhausts the modulus, as each prime is coprime to some weight. The projection, box endpoints and fractional knapsack comparisons of Lemma~\ref{lem:menu} require field arithmetic, comparisons and floors of field elements. The projection formulas have fixed arithmetic depth in the inner products of input rows. Their power-basis coefficients have polynomial bit length, as do the squared sines of all acute angles between distinct rows. Root separation gives $\log(1+1/\sigma)\le\operatorname{poly}(L)$. To compare a field element with an integer, reduce their difference in the power basis and test its sign at the specified root by real-root isolation. Binary search then computes the required floors in polynomial time. Thus all integers in the modulus updates, including the final translation by the remaining stock, have polynomial bit length.

For disposal, Theorem~\ref{th:main} now identifies $D(k)$ with the distance to $[k]$. Breadth-first search on $Q$ examines at most $t|Q|$ arcs and recovers a shortest discard from its predecessor edges. Alternatively, every shortest discard satisfies $0\le a_z<g$. Each $m_j$ divides $g$, so enumerate
\[
 y_j=((Uk)_j\bmod m_j)+m_j\ell_j,\qquad 0\le\ell_j<g/m_j .
\]
For each $y$, take $a=U^{-1}y\bmod g$ in least nonnegative coordinates. Since $U$ is invertible modulo $g$, these are precisely the $g^t/|Q|$ candidates in the target class. Retain one minimizing $\sum_z a_z$. The invariant factors give both search sizes in advance. Either search leaves $k-a\in\Lambda$ above $M_B$, so the preceding construction applies. Finally, $Q$ is a quotient of $(\Z/g)^{r_i}$ for each $i$, with equality for a single group, as in Corollary~\ref{cor:rank}. The other search space has size $|\Lambda/g\Z^t|\le g^{\sum_i(t-r_i)}$ because the columns of the $B_i$ generate this group and its exponent divides $g$.
\end{proof}

Thus explicit agents give a polynomial-time algorithm at fixed $r$ or fixed total corank $\sum_i(t-r_i)$. The bound is fixed-parameter tractable in $(g,r)$. For binary group sizes, these search bounds need not be polynomial in the input length.

\subsection{Rational valuations at the dimension-independent stock bound}
\begin{proposition}\label{prop:algorithm}
Under the sufficient inventory bound for disposal in Theorem~\ref{th:rational}, an allocation with the minimum total discard is computable in polynomial time in the number of agents, the number of types and the binary encoding lengths of the stocks and rational valuations.
\end{proposition}
\begin{proof}
The search graph has at most $g\le n$ vertices. Take as remaining stock $k'$ the inventory after a shortest discard. For each nonzero row choose a B\'ezout vector $u_i$ with $w_i\cdot u_i=1$. The vectors $e_z-w_{iz}u_i$ generate $L_i$, since for $x\in L_i$ their linear combination with coefficients $x_z$ equals $x$. Compute the gcd $s_i$ of their $w_1$-values and a neutral vector $h_i$ attaining that value by B\'ezout's identity.

For $i\ne1$ remove any redundant group while preserving $\gcd(g,s_i:i\ \text{retained})=q$. Each indispensable group uniquely attains the minimum valuation for some prime dividing $g/q$. Thus the size guarantee in Theorem~\ref{th:rational} holds without factoring $g$. Use a B\'ezout representation of $q$ to express $w_1\cdot k'\bmod g$ as a combination of the $s_i$. The same coefficients applied to $h_i$ supply neutral lifts for the retained groups. The residual vector $x$ satisfies $g\mid w_1\cdot x$ and can be lifted in $L_1$ by $x-(w_1\cdot x)u_1$.

For the roundings of Lemma~\ref{lem:balanced}, the edge path of Lemma~\ref{lem:height} uses at most $t$ steps per point. Its small correction modulo $B$ also has a binary-time construction. Starting with $D_0=B$, adjoin off-pivot coordinates that decrease the gcd, obtaining $D_0>\cdots>D_s=1$. In reverse order solve each congruence by modular inversion modulo $D_{j-1}/D_j$, using a coefficient between $0$ and $D_{j-1}/D_j-1$. The sum of these coefficients is at most $B-1$, since the product of the ratios is $B$. The pivot now removes the remaining multiple of $B$. This gives the same norm bound with polynomially many arithmetic operations on polynomial-length integers. Coefficients of a B\'ezout combination of $t$ entries of magnitude at most $B$ can, for instance, be maintained with $O(t\log(2B))$ bits by successive extended gcd operations.

It remains to allocate the divisible remainder. In the modulus construction of Theorem~\ref{th:div}, visit each group once and take the largest factor of the outstanding modulus coprime to its weight, omitting a factor of one. Repeated gcd and division find this factor, and every prime power is taken by some group. The box optimization in Lemma~\ref{lem:menu} is fractional knapsack with one constraint, solvable by sorting the gain per unit of constraint consumption after starting at the corner of least anchor value. The point $x$ uses only rational operations on rational inputs. If some row is zero, apply the zero-one construction in the proof of Theorem~\ref{th:rational} immediately, then allocate the divisible remainder. No discard is needed.
\end{proof}

\section{The stock of a full-support type}\label{app:full-coin}

We prove Theorem~\ref{th:one}(1). Fix a full-support type \(c\) and work in coin units: agent \(i\) values a copy of \(z\) at \(a_{iz}=v_{iz}/v_{ic}\), so \(a_{ic}=1\). Put \(p_z=\max_i a_{iz}\), \(P=\max_z p_z\) and \(m=\min\{a_{iz}:a_{iz}>0\}\); thus \(m\le1\le P\). Omit globally valueless types and assume \(p_z\ge1\) for every nonconstant column. A constant column has a common price, possibly below one.

\paragraph{Idea.} Separating all distinct bids on a column costs inversely in the smallest gap between bids. We separate only bids that differ by more than the scale \(\delta=m/(128t)\), on columns with some bid below one, and we place the cuts on a randomly shifted grid of width \(\delta\); the expected inverse width of the cuts that actually occur is then independent of the bid spacing. Agents in the same grid segments form a class and agree within \(\delta\) on every separated column. All other goods are sold at an integer number of coins plus a small residual, and the residuals are reconciled inside each class with a single nearly cheapest payment good.

\paragraph{Conventions.} For bundles \(A_i,A_j\) the \emph{comparison} of \(i\) toward \(j\) is \(v_i(A_j)-v_i(A_i)\). EF asks that it be at most zero, EFX that it be at most zero after deleting any single good from \(A_j\). Additions common to all members of a class cancel in comparisons inside that class. Each class \(C\) receives a payment type \(b_C\), and each member \(i\in C\) the \emph{payment unit} \(h_i=a_{ib_C}\); a quantity is ``in units'' when it is measured in the observer's own payment unit. The constants \(\delta,G,G',B,H_0,L,D,A\) are local to this appendix. In particular \(H_0\) is a per-agent reserve quota and not a set of types.

\paragraph{Parameters and roadmap.}
Set
\[
\begin{aligned}
 \delta&=m/(128t),& G&=3t,\qquad G'=\lceil G+1\rceil,\qquad B=10,\\
 H_0&=\lceil(G+1)/m\rceil+10t+8,& L&=2(G+1)/m+24t+6,\\
 D&=1+\delta(G/m+t+1),&
 A&=16+2D+t\delta(1+(1+\delta)/m)+2\delta G/m .
\end{aligned}
\]
Here \(G\) bounds the residual income of one agent (Subsection~\ref{subsec:full-batch}), \(B\) is a baseline quota covering signed trades (Lemma~\ref{lem:full-settle}), \(H_0\) is the reserve of payment goods, \(D\) bounds the rounding of class charges (Subsection~\ref{subsec:full-multi}), and \(A+Le\) is the cross-class margin that the cuts must supply when two agents differ by \(e\) on separated columns (Lemma~\ref{lem:full-ledger}). We have \(A,D=O(1)\) and \(H_0,L=O(t/m)\). The construction has six stages.
\begin{enumerate}
\item \emph{Cuts and baseline} (Subsection~\ref{subsec:full-sep}): choose the grid shift, execute weak-EF cut transfers on active columns, form the classes, choose the payment types, and hand out the baseline quotas and full rounds.
\item \emph{Pricing} (Subsection~\ref{subsec:full-batch}): sell each remaining batch of a type with \(p_z\ge1\) for an integer coin face plus a residual below two coins, and collect cheap common-price leftovers into one charge.
\item \emph{Settlement lemma} (Subsection~\ref{subsec:full-settle}): inside one class, equalize scores of spread at most one and absorb slightly cheaper goods by signed trades of at most five copies, in a closed (type-conserving) or protected variant.
\item \emph{Several classes} (Subsection~\ref{subsec:full-multi}): settle a smallest class in protected mode, sell its fewer than \(|C_0|\) released copies per type to a largest other class, fix class charges, divide the free coins at two adjacent levels, and settle the remaining classes in closed mode.
\item \emph{One class} (Subsection~\ref{subsec:full-single}): the same accounts with a common payment unit.
\item \emph{Ledger and budget} (Subsection~\ref{subsec:full-ledger}): bound every cross-class residual by the cut margin and collect the coin budget~\eqref{eq:full-budget}.
\end{enumerate}

\subsection{Separating bids with a bounded stock}\label{subsec:full-sep}

\paragraph{Cuts and transfers.}
Let \(z\ne c\) be a column with some positive bid below one, and let \(r\le n\) be the number of its distinct positive bids. Fix a grid of width \(\delta\) shifted by \(\theta\in[0,\delta)\). A \emph{cut} is a pair \(l<u\) of consecutive positive bids separated by a grid point; if some bid is zero, the pair \((0,u)\) with \(u\) the least positive bid is also a cut, the \emph{zero cut}. The segments between consecutive cuts have diameter less than \(\delta\). At every cut \((l,u)\) offer
\[
 Q=\left\lceil4(A+2\delta L+2)/(u-l)+8L\right\rceil
\]
copies of \(z\) to each high bidder (bid at least \(u\)) and \(\lceil Q(l+u)/2\rceil\) coins to each low bidder (bid at most \(l\)). At the zero cut make in addition an \emph{extra} transfer of \(G'\) coins to each zero bidder and \(n+\lceil2G'/u\rceil\) copies of \(z\) to each positive bidder. Let \(K_z\) be the total coin cost of these transfers, and \(R_z\) their total cost in copies of \(z\) plus \(B+H_0\) copies per positive bidder. The transfers are executed only on the \emph{active} set
\[
 \mathcal S=\{z\ne c:\ p_z>0,\ \min_i a_{iz}<1,\ k_z\ge R_z\}.
\]
A noncoin column with all bids at least one gets \(R_z=n\), \(K_z=0\): distribute complete rounds to everyone. Such columns, and columns with some bid below one but \(k_z<R_z\), are \emph{inactive}. They use no reserves and never serve as payment or trade goods. The rounds are common to all agents; the fewer than \(n\) leftover copies of an all-high column and the entire stock of an inactive column with a low bid are priced in Subsection~\ref{subsec:full-batch}.

\paragraph{Classes and payment types.}
Two agents belong to the same \emph{class} if they lie in the same segment on every active column, zero counting as its own segment. For agents \(i,j\) in different classes put
\[
 e=e_{ij}=\max_{z\in\mathcal S\cup\{c\}}|a_{iz}-a_{jz}|.
\]
Let \(\mu_i\) be the least positive price of \(i\) on \(\mathcal S\cup\{c\}\). Within each class \(C\) choose a payment type \(b_C\in\mathcal S\cup\{c\}\) as follows.
\begin{itemize}
\item With several classes, a fixed representative of \(C\) takes a type attaining her \(\mu\). It is \(b_C\) if her price for it plus \(\delta\) is at most one; otherwise \(b_C=c\).
\item With just one class, \(b_C\) is the cheapest of \(c\) and the positive constant active columns.
\end{itemize}
For \(i\in C\) put \(h_i=a_{ib_C}\). Let \(Z_C\) be the set of positive active types that some member of \(C\) prices below her own \(h_i\), and put
\[
 d_{iz}=a_{iz}/h_i-1,\qquad \epsilon_i=\sum_{z\in Z_C}|d_{iz}|,\qquad
 E_C=\sum_{z\in Z_C}\max_{i\in C}|d_{iz}|.
\]
Exchanging one copy of \(b_C\) for one copy of \(z\in Z_C\) changes \(i\)'s utility by exactly \(d_{iz}\) units.

\begin{lemma}[Shifted-grid separation and class payment units]\label{lem:full-sep}
On each noncoin column with \(\min_i a_{iz}<1\) one can choose \(\theta\in[0,\delta)\) among at most \(n\) candidates so that the following hold.
\begin{enumerate}
\item Every ordinary and extra cut transfer is weak EF. On each column \(\sum Q=O(nt/m)\), \(R_z=O(n^2t/m)\) and \(K_z=O(n^2tP/m)\).
\item For agents \(i,j\) in different classes with \(e=e_{ij}\), the ordinary cut transfers give \(i\) an advantage over \(j\) strictly exceeding \(A+Le\).
\item If \(i\) and \(j\) have different supports on \(\mathcal S\), the extra transfers give \(i\) a further advantage of at least \(G'\) over \(j\), plus at least \(n a_{iz}\) for every \(z\in\mathcal S\) with \(a_{iz}>0=a_{jz}\).
\item Within every class \(C\), the units \(h_i\) lie in \([m,1]\) and have spread at most \(\delta\), so any two differ by a factor at most two. With several classes, \(h_i-2\delta\le\mu_i\le h_i\). Moreover \(|d_{iz}|\le2\delta/m\), hence \(\epsilon_i\le E_C\le2t\delta/m\le1/64\), and every positive active good is worth at least \(1-\epsilon_i\) units to \(i\in C\).
\end{enumerate}
\end{lemma}
\begin{proof}
For a uniformly random shift \(\theta\in[0,\delta)\), a gap \(u-l\) between consecutive positive bids is cut with probability \(\min\{1,(u-l)/\delta\}\), so
\[
 \mathbb E_\theta\sum_{(l,u)\text{ cut}}\frac1{u-l}
 =\sum_{l,u\text{ consecutive}}\min\left\{\frac1{u-l},\frac1\delta\right\}
 \le\frac{r-1}{\delta}.
\]
The set of cuts changes only when \(\theta\) passes a bid modulo \(\delta\). Testing one shift between each pair of cyclically successive residues, at most \(n\) shifts, finds one attaining at most the mean. The zero cut has \(u\ge m\ge\delta\). Summing the two terms of \(Q\) gives \(\sum Q=O(n(A/\delta+L))=O(nt/m)\) because \(\delta L=O(1)\). Each cut gives at most \(Q\) copies to each of at most \(n\) high bidders and at most \(\lceil QP\rceil\) coins to each of at most \(n\) low bidders; the extra transfer adds at most \(n+\lceil2G'/m\rceil\) copies per positive bidder and \(G'\) coins per zero bidder. Since \(B+H_0=O(t/m)\), we obtain \(R_z=O(n^2t/m)\) and \(K_z=O(n^2tP/m)\).

At an ordinary cut \((l,u)\), a bidder at distance \(\rho=|a_{iz}-(l+u)/2|\) from the midpoint values her own side above the other by at least \(Q\rho-1\): a high bidder gets \(Qa_{iz}\) against \(\lceil Q(l+u)/2\rceil\), a low bidder the reverse. Since \(\rho\ge(u-l)/2\) gives \(Q\rho\ge2(A+2\delta L+2)>1\), the cut is weak EF. At the extra transfer a zero bidder gains \(G'\) over nothing, while a positive bidder with \(a_{iz}\ge u\) values her copies at \((n+\lceil2G'/u\rceil)a_{iz}\ge na_{iz}+2G'\), a gain of at least \(G'+na_{iz}\) over the zero bidder's coins. This proves~(1) and~(3). On every other cut an agent is weakly ahead by~(1), so it suffices to exhibit one cut with the advantage claimed in~(2).

For~(2), \(i\) and \(j\) are separated by a cut on some active column. If \(e<2\delta\), any such cut has \(\rho\ge(u-l)/2\), so
\[
 Q\rho-1\ge2(A+2\delta L+2)-1>A+2\delta L>A+Le .
\]
If \(e\ge2\delta\), take a column \(z\in\mathcal S\) attaining \(e\) and the first cut \((l,u)\) from \(j\)'s bid toward \(i\)'s. Its endpoint on \(j\)'s side lies in \(j\)'s segment, so within \(\delta\) of \(j\)'s bid. Hence \(i\)'s distance \(\rho\) from the midpoint satisfies \(\rho\ge(u-l)/2\) and \(\rho\ge(e-\delta)/2\ge e/4\). Applying the first bound to the first summand of \(Q\) and the second to \(8L\) gives
\[
 Q\rho-1\ge2(A+2\delta L+2)+2Le-1>A+Le .
\]

For~(4), consider first several classes. Members of \(C\) are within \(\delta\) of the representative on every active column and agree on \(c\), so the \(h_i\) have spread at most \(\delta\). If \(b_C\ne c\), then \(h_i\le a_{\mathrm{rep},b_C}+\delta\le1\) and \(\mu_i\ge\mu_{\mathrm{rep}}-\delta=a_{\mathrm{rep},b_C}-\delta\ge h_i-2\delta\). If \(b_C=c\), then \(h_i=1\) and \(\mu_i>\mu_{\mathrm{rep}}-\delta>1-2\delta\). In both cases \(\mu_i\le h_i\), and \(h_i\ge m\). Since \(\delta\le m/128\), any two units differ by a factor at most two. A column \(z\in Z_C\) is priced below \(h_j\) by some \(j\in C\), so \(a_{iz}<h_j+\delta\le h_i+2\delta\), while \(a_{iz}\ge\mu_i\ge h_i-2\delta\). With a single class \(h_i=h\le1\) is common, and every active nonconstant column has a bid of at least one, hence all its bids are at least \(1-\delta\ge h-\delta\); constant active columns cost at least \(h\). In both cases \(|d_{iz}|\le2\delta/h_i\le2\delta/m\), so \(E_C\le2t\delta/m\le1/64\). Finally a positive active \(z\) has \(a_{iz}\ge h_i\) if \(z\notin Z_C\) and \(a_{iz}/h_i=1+d_{iz}\ge1-\epsilon_i\) otherwise.
\end{proof}

\paragraph{Baseline.} Allocate \(H_0\) copies per positive bidder on each active column and on \(c\), except that class \(C\)'s \(|C|H_0\) copies of \(b_C\) are set aside as its \emph{reserve}; the settlement below hands them out. On each active column allocate a further \(B\) copies per positive bidder, then distribute as many full rounds as possible among the positive bidders. Each of these allocations gives every agent the same amount of every type she values, so it is weak EF, and it is common within each class because members share their supports on \(\mathcal S\). Below only changes relative to the cuts, rounds and baseline enter comparisons.

\subsection{Pricing a batch of remaining goods}\label{subsec:full-batch}

\begin{lemma}[Batch pricing and residual deletion]\label{lem:full-batch}
Let \(k>0\) be the remaining stock of a noncoin type \(z\) with \(p_z\ge1\). Set the integer coin face \(f_z=\lfloor kp_z\rfloor-1\ge0\) and the residual
\[
 s_z=\max_i (ka_{iz}-f_z)/h_i ,
\]
the maximum being over all agents, and award the batch to a maximizer \(w\), charging her \(f_z\) coins and \(s_z\) units. Then \(s_z\ge1\) and \(h_w s_z<2\). Every observer \(i\) values the batch at most \(f_z+h_i s_z\), with equality for \(w\), and after deleting any single item at most \(f_z+h_i(s_z-1)\).
\end{lemma}
\begin{proof}
Since \(k\ge1\) and \(p_z\ge1\), we have \(f_z\ge0\). At a highest bidder, \(kp_z-f_z\in[1,2)\), so \(s_z\ge1/h_i\ge1\), and \(h_w s_z=ka_{wz}-f_z\le kp_z-f_z<2\). By definition \(ka_{iz}\le f_z+h_i s_z\) for every \(i\), with equality for \(w\). After deleting one copy the value is \((k-1)a_{iz}\). If \(a_{iz}\ge h_i\), this is at most \(f_z+h_i s_z-h_i\). If \(a_{iz}<h_i\le1\), it is at most \(k-1\le\lfloor kp_z\rfloor-1=f_z\le f_z+h_i(s_z-1)\).
\end{proof}

Faces are deducted from the winner's coins in Subsection~\ref{subsec:full-multi}. Every observer values the batch at its face plus at most \(s_z\) units, so in all comparisons the face cancels and the batch counts as an income of \(s_z\) units to its winner. Deleting a batch item lowers this accounted value by at least one unit.

Every remaining type with \(p_z<1\) has a common price, by the assumption on nonconstant columns. With several classes let \(C_0\) be a smallest class and let \(w\) minimize \(h_i\) on \(C_0\). Give all these \emph{cheap common goods} to \(w\) and charge their total price \(V\) as \(\lfloor V\rfloor\) coins and \((V-\lfloor V\rfloor)/h_w\) units. An observer \(i\in C_0\) values them at \(\lfloor V\rfloor\) coins plus \((V-\lfloor V\rfloor)/h_i\le(V-\lfloor V\rfloor)/h_w\) units, so the charge bounds their value to \(C_0\); deletions of these goods are handled by keeping \(w\) unenvied inside \(C_0\). With a single class use the same charge for the common goods worth at least \(h\), whose deletion lowers value by at least one unit, and defer the cheaper ones to the settlement.

Write \(\alpha_i\) for agent \(i\)'s total accounted income in units, including the purchased remainders of Subsection~\ref{subsec:full-multi}. Then
\[
 h_i\alpha_i\le G=3t .
\]
Indeed, the batches of Lemma~\ref{lem:full-batch} contribute less than \(2(t-1)\), the cheap common charge less than one, and purchased remainders at most \(t(1+\delta)\), since a buyer gets at most one copy of each type and each copy has residual below \(1+\delta\) coins; their sum is below \(3t\) because \(t\delta=m/128<1\).

\subsection{A common settlement procedure}\label{subsec:full-settle}

The payment type \(b_C\) is only nearly cheapest: types in \(Z_C\) may be slightly cheaper, by up to \(2\delta\), for some members. Deleting such a good from a bundle lowers its value by only \(1-\epsilon_i\) units. The lemma below therefore splits a class into a low-score tier \(I\) and a high-score tier \(I^c\). Members of \(I\) trade toward their own preferred goods in \(Z_C\), gaining a margin of \(2\epsilon_i\) over \(I^c\) that absorbs this shortfall; the margin is small enough that \(I^c\) stays ahead of \(I\).

\begin{lemma}[Local class settlement]\label{lem:full-settle}
Fix a class \(C\) and measure each member's utilities in her own units. Suppose the members have \emph{scores} \(x_i^0\) with \(\max_i x_i^0-\min_i x_i^0\le1\) such that, for all \(i,j\in C\), the comparison of \(i\) toward \(j\) is at most \(x_j^0-x_i^0\). In the protected version below, fix a member \(w_0\) attaining \(\min_i x_i^0\). Suppose further that deleting from \(A_j\) any single good, other than a good of \(w_0\) in the protected version, lowers this bound by at least \(1-\epsilon_i\) (an \emph{ordinary deletion}). Optionally, when \(h_i=h\) is common (the single-class case), let there be an unassigned \emph{pool} of common-price goods, each of price less than one unit. Then there are integers \(t_{iz}\) (\(i\in C\), \(z\in Z_C\)), executed as \(t_{iz}\) copies of \(z\) for \(i\) paid by \(t_{iz}\) copies of \(b_C\) from \(i\), together with an assignment of the pool, such that:
\begin{enumerate}
\item \(|t_{iz}|\le5\). In the \emph{closed} version \(\sum_{i\in C} t_{iz}=0\) for every \(z\in Z_C\). In the \emph{protected} version, which has an empty pool, \(\sum_{i\in C} t_{iz}=-r_z\), so \(r_z\in\{0,\ldots,|C|-1\}\) copies of each \(z\in Z_C\) are released from \(C\).
\item All comparisons within \(C\) satisfy EFX under every ordinary deletion and every deletion of a pool good.
\item In the protected version, no member of \(C\) strictly envies \(w_0\), even before deletion. In particular every deletion from \(A_{w_0}\) is covered.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Tiers.} Insert the pool goods in decreasing order of price, each into a currently lowest score, and call the resulting scores \(x_i\). Put \(w=\min_i x_i\) and \(I=\{i:x_i\le w+1/4\}\). Inserting a good worth less than one into a minimum keeps the spread at most one, and the minimum never decreases. Hence
\begin{equation}\label{eq:full-recipient}
 w\le x_i\le w+1\quad(i\in C),\qquad x_j\le w+p\ \text{ if \(j\) received a pool good of price \(p\)},
\end{equation}
since \(j\)'s last good cost at most \(p\) and was inserted at a score at most \(w\). Without a pool, \(x_i=x_i^0\).

\emph{Base trades.} On each \(z\in Z_C\) prescribe \(s_{iz}=2\operatorname{sgn}(d_{iz})\) for \(i\in I\) and \(s_{iz}=0\) for \(i\notin I\). Write \(\mathbf d_i=(d_{iz})_z\) and \(\mathbf s_i=(s_{iz})_z\). A member \(i\in I\) gains \(\mathbf d_i\cdot\mathbf s_i=2\epsilon_i\) units from her own base trades and values those of any \(j\) at \(\mathbf d_i\cdot\mathbf s_j\le2\epsilon_i\). To balance the trades, set
\[
 c_z=\left\lceil |C|^{-1}\textstyle\sum_i s_{iz}\right\rceil,\qquad
 r_z=|C|c_z-\textstyle\sum_i s_{iz}\in\{0,\ldots,|C|-1\}.
\]
In the closed version hand these \(r_z\) copies to distinct members: if the pool is nonempty, first to members of \(I\) in decreasing order of \(d_{iz}\), then any excess to members outside \(I\); otherwise arbitrarily. Write \(r_{iz}\in\{0,1\}\) for these \emph{binary copies} and \(\mathbf r_i=(r_{iz})_z\). In the protected version \(r_{iz}=0\) and all \(r_z\) copies are released. Set
\[
 t_{iz}=s_{iz}-c_z+r_{iz}.
\]
Since \(|s_{iz}|\le2\), we have \(|c_z|\le2\) and \(t_{iz}\in[-4,5]\). The sum \(\sum_i t_{iz}\) is \(0\) in the closed version and \(-r_z\) in the protected one, proving~(1). The common part \(-c_z\) is the same for every member and cancels in comparisons.

\emph{Reference charges.} In the closed version with a nonempty pool, the binary copies give some members of \(I\) a surplus that payment goods alone would not compensate. We charge it in pool goods instead. For each \(z\) with \(r_z>0\) let \(\pi_z\) be the last bid \(d_{iz}\) among the binary copies handed to \(I\); put \(\pi_z=0\) otherwise. For every \(i\in I\) and every \(z\) with \(r_z>0\), we have \(r_{iz}=1\) only if \(d_{iz}\ge\pi_z\) and \(r_{iz}=0\) only if \(d_{iz}\le\pi_z\), so \(\mathbf r_i\) maximizes \((\mathbf d_i-\boldsymbol\pi)\cdot\mathbf r\) over all binary vectors \(\mathbf r\) supported on \(\{z:r_z>0\}\). Define
\[
 \tau_i=\boldsymbol\pi\cdot\mathbf r_i-\min_{j\in I}\boldsymbol\pi\cdot\mathbf r_j\qquad(i\in I),
\]
and let \(\mathbf r_*\) be a minimizer among \(\{\mathbf r_j:j\in I\}\), so that \(\boldsymbol\pi\cdot\mathbf r_i-\boldsymbol\pi\cdot\mathbf r_*=\tau_i\). Each \(|\pi_z|\le\max_{j\in C}|d_{jz}|\), so \(0\le\tau_i\le E_C\). Every \(\mathbf r_j\) (\(j\in C\)) is supported on \(\{z:r_z>0\}\). For \(i,j\in I\), optimality gives \(\mathbf d_i\cdot\mathbf r_i-\tau_i\ge\mathbf d_i\cdot\mathbf r_j-\tau_j\). For \(i\in I\) and any \(j\in C\), optimality against \(\mathbf r_*\) gives
\begin{equation}\label{eq:full-binary}
 \tau_i+\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i)
 \le\mathbf d_i\cdot(\mathbf r_j-\mathbf r_*)\le\epsilon_i .
\end{equation}
With an empty pool, or in the protected version, set \(\tau_i=0\). Then~\eqref{eq:full-binary} still holds, because \(|\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i)|\le\epsilon_i\) for binary vectors. The charges \(\tau_i\) are used only to redistribute the pool; physically each net copy costs one payment good.

\emph{Redistributing the pool.} Take back the pool goods held by \(I\) and reinsert them, in their original decreasing order, each into a currently lowest member of \(I\), now starting from the scores \(x_i^0+\tau_i\). Members outside \(I\) keep their goods. Call the resulting scores \(y_i\) (\(i\in I\)); with an empty pool \(y_i=x_i^0+\tau_i\). The original insertions into \(I\) were greedy within \(I\). Greedy insertion is monotone in the starting scores and commutes with a common translation, and the starts increased by amounts in \([0,E_C]\). Comparing with the original scores therefore gives
\begin{equation}\label{eq:full-y}
 w\le\min_{i\in I}y_i\le w+E_C,\qquad
 \max_{i\in I}y_i\le w+1/4+E_C,\qquad
 y_j\le\min_{i\in I}y_i+p
\end{equation}
when \(j\in I\) holds a pool good of price \(p\).

\emph{Comparison bounds.} Let \(\Pi_k\) be the total price of the pool goods finally held by \(k\), and write \(\Delta_{ij}\) for the comparison of \(i\) toward \(j\) in \(i\)'s units, without the common part of the trades. By the hypothesis on \(x^0\) and additivity,
\[
 \Delta_{ij}\le(x_j^0+\Pi_j)-(x_i^0+\Pi_i)+\mathbf d_i\cdot(\mathbf s_j-\mathbf s_i)+\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i).
\]
For \(k\in I\) we have \(x_k^0+\Pi_k=y_k-\tau_k\), and for \(k\notin I\) we have \(x_k^0+\Pi_k=x_k\) and \(\mathbf s_k=0\). Put \(\lambda_i=\epsilon_i\) in the closed version with an empty pool and \(\lambda_i=0\) otherwise. The four cases are as follows.
\begin{itemize}
\item \(i,j\in I\): the base trades contribute \(\mathbf d_i\cdot\mathbf s_j-2\epsilon_i\le0\), and \(\tau_i-\tau_j+\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i)\le\lambda_i\) by optimality, by \(|\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i)|\le\epsilon_i\), or because \(\mathbf r=0\). Thus \(\Delta_{ij}\le y_j-y_i+\lambda_i\).
\item \(i\in I\), \(j\notin I\): \(\Delta_{ij}\le x_j-y_i-2\epsilon_i+\tau_i+\mathbf d_i\cdot(\mathbf r_j-\mathbf r_i)\le x_j-y_i-\epsilon_i\) by~\eqref{eq:full-binary}.
\item \(i\notin I\), \(j\in I\): using \(\tau_j\ge0\), \(\mathbf d_i\cdot\mathbf s_j\le2\epsilon_i\) and binary copies, \(\Delta_{ij}\le y_j-x_i+3\epsilon_i\).
\item \(i,j\notin I\): \(\Delta_{ij}\le x_j-x_i+\epsilon_i\).
\end{itemize}
An ordinary deletion lowers \(\Delta_{ij}\) by at least \(1-\epsilon_i\), and deleting a pool good of price \(p\) lowers it by \(p\). EFX therefore holds if each bound is at most \(1-\epsilon_i\) in general and at most \(p\) when \(j\) holds a pool good of price \(p\). Recall \(x_i\le w+1/4\) on \(I\) and \(x_i>w+1/4\) off \(I\). By~\eqref{eq:full-recipient} and~\eqref{eq:full-y} the bounds become
\[
\begin{array}{c|c|c}
 \text{observer}\to\text{target}&\text{general bound}
   &\text{target holds a pool good of price }p\\ \hline
 I\to I &1/4+E_C+\lambda_i&p\\
 I\to I^c&1-\epsilon_i&p-\epsilon_i\\
 I^c\to I&E_C+3\epsilon_i&p-1/4+E_C+3\epsilon_i\\
 I^c\to I^c&3/4+\epsilon_i&p-1/4+\epsilon_i
\end{array}
\]
In the first row of the last column \(\lambda_i=0\), because pool goods exist only in the priced case. Since \(\epsilon_i\le E_C\le1/64\), every general bound is at most \(1-\epsilon_i\) and every bound in the last column is at most \(p\). This proves~(2).

\emph{Protection.} In the protected version the pool is empty, so \(x=x^0\), \(\tau=0\) and \(\mathbf r=0\), and \(w_0\in I\) because \(x^0_{w_0}=w\). A member \(i\in I\) has \(\Delta_{iw_0}\le x^0_{w_0}-x_i^0+\mathbf d_i\cdot\mathbf s_{w_0}-2\epsilon_i\le0\). A member \(i\notin I\) has \(x_i^0>w+1/4\) and \(\Delta_{iw_0}\le w-x_i^0+2\epsilon_i<0\). This proves~(3).
\end{proof}

\subsection{Applying the settlement with several classes}\label{subsec:full-multi}

Let \(C_0\) be the smallest class chosen in Subsection~\ref{subsec:full-batch}, so \(|C_0|\le n/2\). For a class \(C\) write \(\bar\alpha_C\) for the mean of \(\alpha_i\) over \(C\). Coin accounts will be paid at two adjacent levels, \(u_i\in\{0,1\}\) marking the upper one. All of \(C_0\) gets the same level, and in every other class the upper-level members are those with the smallest \(h_i\). Because \(C_0\)'s settlement does not depend on its level, the steps can be executed in the acyclic order
\begin{quote}
settle \(C_0\) (protected) \(\to\) sell its releases \(\to\) fix charges \(\to\) choose the coin levels \(\to\) settle the other classes (closed).
\end{quote}

\paragraph{Step 1: the protected class.}
In \(C_0\) set \(q_i=\lceil\alpha_w-\alpha_i\rceil+\kappa\), with \(\kappa\) the largest integer such that \(\sum_{i\in C_0}q_i\le|C_0|H_0\), and let \(v=|C_0|H_0-\sum_iq_i\in[0,|C_0|)\) be the unused reserve. The scores \(x_i^0=q_i+\alpha_i\) lie in \([\alpha_w+\kappa,\alpha_w+\kappa+1)\), with \(w\) lowest. They satisfy the hypothesis of Lemma~\ref{lem:full-settle}. Indeed, in units of \(i\), member \(j\) holds \(q_j\) payment goods worth \(q_j\), her awards are worth at most their faces plus \(\alpha_j\) (Lemma~\ref{lem:full-batch} and the cheap common charge, using \(h_i\ge h_w\)), and faces are deducted from equal coin accounts. Ordinary deletions lower the bound by at least \(1-\epsilon_i\) by Lemma~\ref{lem:full-sep}(4) and Lemma~\ref{lem:full-batch}, since coins and payment goods are worth at least one unit. Apply the lemma in protected mode with \(w_0=w\); its part~(3) protects the cheap common goods of \(w\). The trades consume \(\sum_zr_z\) further payment goods. Set
\[
 k_0=\left\lfloor\frac{v-\sum_z r_z}{|C_0|}\right\rfloor ,
 \qquad
 \text{final payment quantity of }i=q_i-\sum_z t_{iz}+k_0 .
\]
Since \(\sum_i t_{iz}=-r_z\), these quantities sum to \(|C_0|H_0-r_b\) with \(r_b=(v-\sum_z r_z)\bmod|C_0|\). The \(r_b\) leftover copies of \(b_{C_0}\) are released together with the \(r_z\). Every released type thus has fewer than \(|C_0|\) copies, and \(-|Z_{C_0}|\le k_0\le0\). The common shift \(k_0\) preserves all comparisons inside \(C_0\) and the protection of \(w\).

\paragraph{Step 2: selling the releases.}
Let \(C\) be a largest class other than \(C_0\); it has more members than there are released copies of any type. For each released type \(z\) that \(C\) values, charge the face \(f'_z=\lfloor\min_{i\in C}a_{iz}\rfloor\). Since \(z\) is active or is \(c\), every residual \(a_{iz}-f'_z\) with \(i\in C\) lies in \([0,1+\delta)\). Sell one copy each to the members of \(C\) in decreasing order of \((a_{iz}-f'_z)/h_i\), charging every buyer the face \(f'_z\) and the last winning bid \(\pi'_z\) in units. Buyers value their copy at least at the charge and nonbuyers value a copy at most at it, so the purchases are weak EF after charges inside \(C\). A buyer's surplus above her charge is at most \(\delta(1+(1+\delta)/m)\) coins, by comparing her prices with those of the last buyer and using \(\pi'_z\le(1+\delta)/m\). Deleting a purchased copy removes at least \(1-\epsilon_i\) units by Lemma~\ref{lem:full-sep}(4). Add the faces to the buyers' integer charges and the \(\pi'_z\) to their \(\alpha_i\). If \(b_{C_0}=c\), the released coins come from \(C_0\)'s reserve, not from the free coins below; each buyer is charged face one and no units. Released copies that \(C\) values at zero are held back until Lemma~\ref{lem:full-ledger}.

\paragraph{Step 3: class charges.} Put \(k_C=0\) for \(C\ne C_0\) and \(k_{C_0}=k_0\). Every member of \(C\) is charged the common integer
\[
 g_C=\left\lfloor(\min_{i\in C}h_i)(\bar\alpha_C+k_C)\right\rfloor
\]
coins. It converts the class's average income in units into coins, so that the accounted wealths of all agents nearly agree (Lemma~\ref{lem:full-ledger}). Let \(\varphi_i\) be \(i\)'s total integer charge: the faces of her batches, her cheap common charge, her purchase faces and \(g_C\).

\paragraph{Step 4: coin levels.} Let \(K\) be the coin stock left after the baseline and the cut transfers, and write \(K+\sum_i\varphi_i=nX+r\) with \(0\le r<n\). Agent \(i\) receives \(X+u_i-\varphi_i\) coins, where exactly \(r\) agents have \(u_i=1\). If \(r\le n-|C_0|\), choose them all outside \(C_0\). Otherwise choose all of \(C_0\) and \(r-|C_0|\) agents outside; this is possible because \(r>n-|C_0|\ge|C_0|\). Within each other class, choose the smallest \(h_i\) first. The coin accounts conserve \(K\), because \(\sum_i(X+u_i-\varphi_i)=K\).

\paragraph{Step 5: the other classes.}
Settle each class \(C\ne C_0\). Let \(h_0\) be the largest \(h_i\) among its upper-level members and put \(\ell_i=u_i/h_0\), or \(\ell_i=0\) if \(C\) has no upper-level member. An upper-level coin is worth \(1/h_i\) units to \(i\), and the ordering of the levels gives
\[
 u_j/h_i-\ell_j\le u_i/h_i-\ell_i\qquad(i,j\in C):
\]
an upper member has \(1/h_i\ge1/h_0\), and a lower member has \(h_i\ge h_0\). Round
\[
 H_0+\bar\alpha_C+\bar\ell_C-\alpha_i-\ell_i
\]
by the largest-remainder rule to integers \(q_i\) with total \(|C|H_0\). The scores \(x_i^0=q_i+\alpha_i+\ell_i\) have spread at most one. They bound every comparison inside \(C\) by \(x_j^0-x_i^0\): the class charge is common, faces cancel, awards are worth at most their accounted income (Lemma~\ref{lem:full-batch} and the purchase prices), and the coin options satisfy the displayed inequality. Ordinary deletions are as in Step~1. Apply Lemma~\ref{lem:full-settle} in closed mode with an empty pool. Closed trades release nothing.

\paragraph{Reserve and coin bounds.}
In every class write \(q_i-H_0=\bar\alpha_C-\alpha_i+\xi_i\). In an ordinary class \(|\xi_i|\le1/\min_{j\in C}h_j+1\), from the range of \(\ell_i\) and the rounding; in \(C_0\), \(|\xi_i|\le2\) from the two roundings. Hence \(h_i|\xi_i|\le4\) and \(|q_i-H_0|\le(G+1)/m+2\). The reserve \(H_0\) covers this deviation, payment for at most five copies per traded column, and the shift \(|k_C|\le t+1\). The \(B\) baseline copies cover the negative deliveries \(t_{iz}\ge-4\). Class charges lie between \(-t-2\) and \(2G+t+1\), and an agent's purchase faces total at most \(tP\). The coin accounts are nonnegative once \(X\ge\max_i\varphi_i\). Since \(n\max_i\varphi_i-\sum_i\varphi_i\) is at most \(n-1\) times the sum of the nonnegative faces plus \(n\) times the range of the remaining charges, this holds when the free coins exceed \((n-1)\) times the total face value by another \(n\lceil2G+2t+4+tP\rceil\) coins.

\subsection{Applying the settlement with a single class}\label{subsec:full-single}

Here the payment unit \(h\) is common. Use the same coin accounts without a class charge, with any \(r\) members at the upper level. Round \(H_0+\overline{\alpha+u/h}-\alpha_i-u_i/h\) by the largest-remainder rule to integers \(q_i\) with total \(nH_0\). The scores \(x_i^0=q_i+\alpha_i+u_i/h\) have spread at most one and bound all comparisons, as in Step~5. Apply Lemma~\ref{lem:full-settle} in closed mode with the deferred common goods as its pool; each costs less than one unit. Since \(|q_i-H_0|\le(G+1)/m+1\), the reserve \(H_0\) again covers every payment.

\subsection{Comparisons across classes and the coin budget}\label{subsec:full-ledger}

Let \(i\) evaluate the bundle of \(j\) in a different class \(C=C_j\), and write \(b_j=b_C\). Remove from both bundles the cut transfers, full rounds and baseline quotas; by Lemma~\ref{lem:full-sep} they give \(i\) an advantage exceeding \(A+Le\). What remains of \(j\)'s bundle is
\begin{itemize}
\item \(X+u_j-\varphi_j\) coins, where \(\varphi_j=f_j+g_C\) and \(f_j\) is the total face of \(j\)'s awards;
\item \(\omega_j-\sum_zt_{jz}\) copies of \(b_j\) beyond the baseline, where \(\omega_j=q_j-H_0+k_C\);
\item \(t_{jz}\) copies of each \(z\in Z_C\);
\item the awards \(B_j\): her batches, the cheap common goods if \(j=w\), and her purchased copies.
\end{itemize}
Its value to \(i\) in coins is therefore
\[
\begin{aligned}
 R_{ij}&=T_j+\mathcal A_{ij}+\mathcal P_{ij}+\mathcal S_{ij},\\
 T_j&=X+u_j-g_C+h_j(\alpha_j+\omega_j),\\
 \mathcal A_{ij}&=a_i\cdot B_j-f_j-h_j\alpha_j,\\
 \mathcal P_{ij}&=(a_{i b_j}-h_j)\omega_j,\\
 \mathcal S_{ij}&=\sum_{z\in Z_C}(a_{iz}-a_{i b_j})t_{jz}.
\end{aligned}
\]
Here \(T_j\) is \(j\)'s accounted wealth, \(\mathcal A_{ij}\) the excess of \(i\)'s value of \(j\)'s awards over their accounting, \(\mathcal P_{ij}\) the difference between \(i\)'s and \(j\)'s prices for the payment goods, and \(\mathcal S_{ij}\) the value of the trades. The same formula with \(i=j\) gives \(i\)'s own residual \(R_{ii}\).

\begin{lemma}[Cross-class residual ledger]\label{lem:full-ledger}
For agents \(i,j\) in different classes with \(e=e_{ij}\),
\[
 R_{ij}-R_{ii} < A+Le+G\,\mathbf1_{\{\text{supports on }\mathcal S\text{ differ}\}}.
\]
Consequently the cut transfers make every cross-class comparison strictly EF, and the held-back zero-price releases can be placed without creating envy.
\end{lemma}
\begin{proof}
Only \(B_j\) can use columns outside \(\mathcal S\cup\{c\}\); payment types, traded types and released types all lie in \(\mathcal S\cup\{c\}\), where \(i\) and \(j\) differ by at most \(e\).

\emph{Wealth.} Since \(\omega_j=\bar\alpha_C-\alpha_j+\xi_j+k_C\),
\[
 T_j-X-u_j=h_j(\bar\alpha_C+k_C)-g_C+h_j\xi_j .
\]
The units in \(C\) exceed their minimum by at most \(\delta\), and \(|\bar\alpha_C+k_C|\le G/m+t+1\), so the first two terms differ by at most \(\delta(G/m+t+1)+1=D\). With \(h_j|\xi_j|\le4\) this gives \(|T_j-X-u_j|\le D+4\), and hence \(T_j-T_i\le2D+9\).

\emph{Awards.} The owner values her awards at least at their accounting, so \(\mathcal A_{ii}\ge0\). Suppose first that \(i\) and \(j\) have the same support on \(\mathcal S\). Their least positive prices there differ by at most \(e\), so Lemma~\ref{lem:full-sep}(4) gives \(|h_i-h_j|\le e+2\delta\). A batch of \(j\) is worth at most \(f_z+h_is_z\) to \(i\) (Lemma~\ref{lem:full-batch}), which exceeds its accounting by \((h_i-h_j)s_z\); summing, with \(\sum s_z\le\alpha_j\le G/m\), gives at most \((e+2\delta)G/m\). The cheap common goods have the same value to everyone and are accounted at exactly that value. A purchased copy is worth at most its owner's charge plus her surplus, and to \(i\) at most \(e\) more. Hence
\[
 \mathcal A_{ij}\le(e+2\delta)G/m+t\delta(1+(1+\delta)/m)+te .
\]
If the supports differ, drop the term \(-h_j\alpha_j\le0\) and bound the residuals above the faces directly: a batch is worth less than \(f_z+2\) to anyone, the cheap common goods less than their face plus one, and a purchased copy less than its face plus \(1+\delta\) to its owner and at most \(e\) more to \(i\). Thus \(\mathcal A_{ij}<2(t-1)+1+t(1+\delta)+te\le G+te\), using \(t\delta<1\).

\emph{Payment goods.} \(\mathcal P_{ii}=0\), and \(|a_{ib_j}-h_j|\le e\) with \(|\omega_j|\le(G+1)/m+2+t+1\), so
\[
 |\mathcal P_{ij}|\le((G+1)/m+t+3)e .
\]

\emph{Trades.} \(\mathcal S_{jj}=h_j\mathbf d_j\cdot\mathbf t_j\), so \(|\mathcal S_{jj}|\le5h_j\epsilon_j<1\), and likewise \(|\mathcal S_{ii}|<1\). Passing from \(j\)'s prices to \(i\)'s changes each coefficient \(a_{iz}-a_{ib_j}\) by at most \(2e\), and there are at most \(t\) traded types with \(|t_{jz}|\le5\le B\). Hence \(|\mathcal S_{ij}|<1+2Bte\).

\emph{Sum.} Since \(R_{ij}-R_{ii}\le(T_j-T_i)+\mathcal A_{ij}+\mathcal P_{ij}+\mathcal S_{ij}-\mathcal S_{ii}\), the four estimates give, for equal supports,
\[
 R_{ij}-R_{ii}<11+2D+2\delta G/m+t\delta(1+(1+\delta)/m)
 +\bigl(G/m+t+(G+1)/m+t+3+2Bt\bigr)e ,
\]
and for differing supports
\[
 R_{ij}-R_{ii}<11+2D+G+\bigl(t+(G+1)/m+t+3+2Bt\bigr)e .
\]
The constant \(11+2D+2\delta G/m+t\delta(1+(1+\delta)/m)\) equals \(A-5\), and both coefficients of \(e\) are at most \(2(G+1)/m+22t+3<L\). This proves the displayed bound. By Lemma~\ref{lem:full-sep}(2)--(3), the ordinary cuts give \(i\) more than \(A+Le\) over \(j\), and when supports differ the extra transfer adds \(G'>G\). So \(i\) strictly prefers her bundle to \(j\)'s, and this applies in both directions.

\emph{Zero-price releases.} Rotate strict envy cycles inside the receiving class until some bundle is unenvied within it, and place the held-back copies there; the class values them at zero, so comparisons inside it stay EFX. Rotations improve the participants and leave the set of bundles unchanged, so every comparison stays as good as before. An outside observer \(i\) who values such a copy of \(z\) has a different support from the receiving class at \(z\in\mathcal S\). Lemma~\ref{lem:full-sep}(3) gives her an advantage of at least \(na_{iz}\), unused above, while fewer than \(n\) copies of \(z\) were released. All cross-class comparisons therefore remain EF.
\end{proof}

\paragraph{Explicit coin budget.}
The coin stock must cover the baseline coin quota, the nonnegativity margin for \(X\ge\max_i\varphi_i\) from Subsection~\ref{subsec:full-multi}, and on each noncoin column either the faces of its entire stock (when \(k_z<R_z\)) or its transfers plus faces on fewer than \(n\) leftover copies per positive bidder. This gives the sufficient coin stock
\begin{equation}\label{eq:full-budget}
 M=n\bigl(H_0+\lceil2G+2t+4+tP\rceil\bigr)
 +\left\lceil\sum_{z\ne c}
 \max\{(n-1)(R_z-1)p_z,\ K_z+(n-1)^2p_z\}\right\rceil .
\end{equation}
The first term inside the maximum covers the faces for a stock below \(R_z\). At or above \(R_z\) at most \(n-1\) items per type remain after transfers and rounds. The face of the cheap common batch is at most the total price of its items, even when it combines several types. With \(H_0=O(t/m)\), \(R_z=O(n^2t/m)\) and \(K_z=O(n^2tP/m)\) from Lemma~\ref{lem:full-sep}(1), we get \(M=O(n^3t^2P/m)\), proving Theorem~\ref{th:one}(1).

\section{The stock of a mixed-support type}\label{app:mixed-coin}

Let \(\mathcal P\) and \(\mathcal Z\) be the positive and zero valuers of \(c\), of sizes \(p,q>0\). Use the row normalization and \(\gamma\) of Theorem~\ref{th:one}. Throughout this appendix, the budget constants \(A,U,L,D,Q,M\) are local to the mixed-support construction, and we set \(b=\lceil1/\eta\rceil\), \(\sigma_\gamma=\sqrt\gamma\), \(s=t-1\), and \(\Phi(T)=\lceil\sqrt2(T+1)/\sigma_\gamma\rceil\); writing \(\sigma_\gamma\) and \(\Phi(T)\) avoids confusion with the full-profile angle parameter \(\sigma\) of Section~\ref{sec:stable} and the type sets \(H\) of Sections~\ref{sec:rich} and~\ref{sec:space}. We may omit globally zero rows and columns as in Section~\ref{sec:one}. In particular \(t\ge2\). For a set \(J\ni c\), the goods outside \(J\) will form a pool and the goods in \(J\) will supply payments. In each nonzero projected class \(C\), fix a type \(h_C\in J\) of least positive value.

\subsection{Shared geometric and residue tools}\label{subsec:mixed-tools}

We begin by collecting four general lemmas on positive additions, integer separation, congruence-preserving remainders and matrix minors. These tools are used both in the mixed-support construction below and in the finite full-support test of Section~\ref{sec:coin-test}.

\begin{lemma}\label{lem:positive-additions}
Fix a nonzero projected class \(C\). Suppose its bundles are EFX within \(C\) and
\[
 v_i(A_j)-v_i(A_i)\le v_i(h_C)\qquad(i,j\in C).
\]
Adding the same bundle of positive-price \(J\)-goods to every member preserves both properties. The displayed condition follows from EFX whenever every target bundle contains an \(h_C\).
\end{lemma}
\begin{proof}
Common additions leave envy gaps unchanged. Deleting an old good uses the old EFX comparison, even if the observer values that good at zero; deleting a new one removes at least \(v_i(h_C)\).
\end{proof}

\begin{lemma}[Reference-menu separation]\label{lem:ref-menu}
Fix a recipient set of size \(m\le n\), a reference projected class with Euclidean unit direction \(v\) retaining a finite menu \(\mathcal B\) of bundles on \(J\), grid steps \(d_z\ge1\), and a margin \(T\ge0\). Put \(\beta=\min_{a\in\mathcal B}v\cdot a\), and for each other nonzero projected direction \(u\) let \(a_u\) be \(u\)'s favorite in \(\mathcal B\). If
\[
 \rho\ge\max\{T+\max_z d_z u_z,\ T+v\cdot a_u-\beta\},
\]
there exist grid offers on \(\prod_z d_z\Z\) such that keeping \(\mathcal B\) for the reference class and letting each other nonzero class choose a favorite offer is weak EF across classes, with margin at least \(T\) in both directions between the reference class and every other nonzero class.

In particular, for \(\mathcal B=\{0\}\), \(d_z=1\) and \(T>0\) (taking \(\rho=T+1\)), shifting the offers to be nonnegative and deleting owner-zero coordinates yields nonnegative bundles on \(J\) that give margin at least \(T\) in both directions across the reference class, assign empty bundles to zero projections, and use at most \(2m\Phi(T)\) copies per type, where
\[
 \Phi(T)=\left\lceil\frac{\sqrt2(T+1)}{\sigma_\gamma}\right\rceil .
\]
\end{lemma}
\begin{proof}
For each distinct nonzero direction \(u\), set
\[
 x_u=a_u+\rho\frac{u-v}{1-u\cdot v}.
\]
Then \(u\cdot x_u=u\cdot a_u+\rho\) and \(v\cdot x_u=v\cdot a_u-\rho\le\beta-T\). The grid-rounding fact of Lemma~\ref{lem:menu}, with objective \(u\) and constraint \(v\cdot y\le\beta-T\), gives a grid offer \(y_u\) with \(u\cdot y_u\ge u\cdot a_u+T\) and \(v\cdot y_u\le\beta-T\). Letting each nonreference class take its favorite of the new offers gives weak EF across classes and margin at least \(T\) in both directions across the reference class.

For \(\mathcal B=\{0\}\), \(d_z=1\) and \(\rho=T+1\), we have \(\norm{u-v}_2^2=2(1-u\cdot v)\), so \(\norm{x_u}_2\le\sqrt2(T+1)/\sigma_\gamma\le \Phi(T)\) and the rounding takes place in \([-\Phi(T),\Phi(T)]^J\). Translating the selected bundles so that their coordinate minima are zero and deleting owner-zero coordinates preserves the stated comparisons and uses at most \(2m\Phi(T)\) copies per type. With just one nonzero class the empty menu suffices.
\end{proof}

The next lemma resolves prescribed congruence residues on a class with identical positive-price holdings; it is used in Section~\ref{sec:coin-test} for the finite full-support sufficiency test (the mixed-support proof in Subsection~\ref{subsec:mixed-main} uses turn-taking or direct congruence padding instead).

\begin{lemma}[Congruence-preserving residue allocation]\label{lem:residue-alloc}
Fix a recipient set of size \(m\le n\) whose projections onto \(J\) are all nonzero, and a class \(B\) in it whose members start with the same bundle of positive-price \(J\)-goods. For each \(z\in J\), let \(1\le d_z\le n\) be a prescribed period and \(r_z\in\{0,\ldots,d_z-1\}\) a target residue. There is an allocation of \(J\)-goods to the recipient set whose total on each \(z\in J\) is congruent to \(r_z\bmod d_z\) and costs at most
\begin{equation}\label{eq:residue-cost}
  2m\bigl(b+2n+\Phi(n+1)\bigr)
\end{equation}
copies per type. Its additions are weak EF between recipient classes, identical and positive on their support within every class other than \(B\), and EFX within \(B\) while preserving the condition of Lemma~\ref{lem:positive-additions}.
\end{lemma}
\begin{proof}
Normalize the projected row of \(B\) to maximum one and put \(h=h_B\). Make one initially empty candidate per member of \(B\). Give each of the \(r_z\) copies with \(z\ne h\) valued by \(B\) to a currently least-valued candidate. Adding an item of value at most one to a minimum keeps the spread at most one. Use at most \(b\) copies of \(h\) per candidate to raise it to the previous maximum or less than one \(h\) above it. Now add the fewer than \(d_h\) copies needed to obtain residue \(r_h\), always to a minimum. The spread stays at most the value of \(h\). Put all zero-price remainders on one lowest candidate. Within \(B\), this candidate is unenvied, and common positive additions preserve its minimum status; deleting a zero-price remainder therefore uses a full EF comparison. The resulting candidates have coordinates in \([0,n+b]\), are EFX within \(B\), and satisfy Lemma~\ref{lem:positive-additions}. If \(B\) is the only class, these candidates suffice without offers or translation.

Otherwise apply Lemma~\ref{lem:ref-menu} with these candidates as \(\mathcal B\), the direction of \(B\) as \(v\), the prescribed grid \(d_z\Z\), and \(T=0,\rho=n+1\). The candidate utility spread in the reference's Euclidean units is at most one, and \(\max_z d_z u_z\le n\), so this choice meets both requirements. Rounding in the grid box enclosing \(x_u\) produces offers of coordinate radius at most \(b+2n+\Phi(n)\le b+2n+\Phi(n+1)\).

Assign the original candidates to \(B\); every other class chooses its favorite offer. These additions are weak EF across classes. Translate each coordinate up by its negative minimum if needed, then discard owner-zero coordinates except \(B\)'s original zero-price remainders. Only grid offers can be negative, so the translation is a multiple of \(d_z\); all added or discarded coordinates preserve the prescribed total residue. The radius bound gives~\eqref{eq:residue-cost}. When the periods \(d_z\) count all positive valuers, distributing the remaining stocks in full rounds is weak EF across the whole population, and within each recipient class the common additions are positive so Lemma~\ref{lem:positive-additions} completes the deletion checks.
\end{proof}

\begin{lemma}[Angular separation from matrix minors]\label{lem:minor-angle}
Let \(\Delta\) be the smallest absolute nonzero \(2\times2\) minor of the row-normalized valuation matrix. If some minor is nonzero, then \(\gamma\ge\Delta^2/(4t)\), so \(2\sqrt t/\Delta\) may replace \(1/\sqrt\gamma\) in either mixed-support bound and in Section~\ref{sec:coin-test}. If every \(2\times2\) minor vanishes then \(\gamma=1\).
\end{lemma}
\begin{proof}
For distinct projected directions represented by rows \(a,d\) on \(J\), some \(2\times2\) minor on \(J\) is nonzero. Subtract from \(a\) its projection on \(d\), leaving \(e\). The minor is unchanged, so on its columns \(i,j\) we have
\[
 \Delta\le |e_i d_j-e_j d_i|\le\sqrt{2}\norm{e}_2
 \le\sqrt{2t}\sin\theta ,
\]
using \(\norm{a}_2\le\sqrt t\) and \(\norm{d}_\infty\le1\). Since \(1-\cos\theta\ge\frac12\sin^2\theta\), this gives \(\gamma\ge\Delta^2/(4t)\). If every \(2\times2\) minor vanishes, no pair of distinct nonzero projected directions exists and \(\gamma=1\).
\end{proof}

\subsection{Exchanging bundles while retaining a cheapest good}\label{subsec:exchanges}

When the abundant noncoin stocks cannot pay every agent in \(\mathcal Z\) directly, we prepare bundles for \(\mathcal Z\) and an unenvied outside pool \(F\) by the following finite exchange lemma.

\begin{lemma}[Cheapest-good exchanges]\label{lem:exchanges}
Fix \(J\ni c\) and an outside multiset. There exists a partial allocation to \(\mathcal Z\) using only outside goods and at most \(qb\) copies of each payment type \(h_C\in J\), leaving an unassigned outside pool \(F\), such that:
\begin{enumerate}
\item every agent in \(\mathcal Z\) weakly prefers her bundle to \(F\);
\item every projected class in \(\mathcal Z\) is internally EFX, and every member of a nonzero projected class \(C\subseteq\mathcal Z\) holds at least one copy of \(h_C\) (so Lemma~\ref{lem:positive-additions} applies);
\item zero-projection agents in \(\mathcal Z\) have no envy toward any nonzero class in \(\mathcal Z\);
\item every nonzero-projection observer in \(\mathcal Z\), measured in her projected Euclidean units on \(J\), has envy at most \(b\) toward any other class in \(\mathcal Z\);
\item every bundle \(A_j\) of a zero projection is EFX for every observer \(i\in\mathcal Z\): \(v_i(A_j-g)\le v_i(A_i)\) for every \(g\in A_j\). This persists under later changes that leave \(A_j\) unchanged and do not decrease \(v_i(A_i)\).
\end{enumerate}
\end{lemma}
\begin{proof}
Initially allocate one \(h_C\) to each member of each nonzero projected class \(C\subseteq\mathcal Z\). Give empty bundles to the zero projections and put all outside goods in a pool. While someone in \(\mathcal Z\) strictly prefers the pool to her bundle, choose an inclusion-minimal submultiset \(S\) still strictly preferred by someone. Every proper submultiset is weakly worse than each agent's current bundle in her own valuation.

If a zero projection strictly prefers \(S\), give it to her and return her previous outside items to the pool. Otherwise choose an improving agent \(i\) of class \(C\) and remove any item \(g\in S\). The bundle \(S-g+b h_C\) still improves \(i\), since \(b v_i(h_C)\ge1\ge v_i(g)\). Within this bundle choose an inclusion-minimal submultiset strictly preferred by some member of \(C\), and give it to such a member. It contains between one and \(b\) copies of \(h_C\), since nobody preferred \(S-g\). Return the recipient's previous outside items to the pool and her previous copies of \(h_C\) to stock. This exchange increases her utility and preserves every other own utility. There are finitely many states, with at most \(qb\) copies of any payment type in use, so the loop terminates with~(1).

Minimality and increasing own utilities maintain EFX within each projected class, and every nonzero-class bundle retains an \(h_C\), giving~(2). Zero projections have no envy toward a nonzero class because its outside part was contained in an unenvied \(S-g\), giving~(3). For~(4), a nonzero-class award adds at most \(b\) goods of value at most one to an unenvied outside part (each worth at most one in projected Euclidean units on \(J\)); a zero-projection award becomes unenvied after removing one outside good, whose value in projected Euclidean units is at most \(1/\eta\le b\) since \(\norm{v_{i,J}}_2\ge\eta\). The initial bundles satisfy the same bounds. For~(5), a zero projection's bundle is either empty or a set \(S\) chosen when no agent preferred a proper submultiset of \(S\) to her bundle at that time. Afterwards own utilities never decrease, which gives~(5) at termination and under the stated later changes.
\end{proof}

\subsection{Choosing who receives the pool and the remainders}\label{subsec:mixed-main}

The construction splits into two regimes according to whether the abundant noncoin stocks can pay every agent in \(\mathcal Z\) enough to dominate the entire outside pool directly. In both regimes the allocation follows four stages:
\begin{enumerate}
\item \emph{Prepare \(\mathcal Z\) and an unenvied pool \(F\)}: either via a common noncoin menu (Case~1, all \(\mathcal Z\)-projections nonzero) or by dropping an agent \(i_0\)'s positively valued types from \(J\) and running Lemma~\ref{lem:exchanges} (Case~2, creating a zero projection \(i_0\)).
\item \emph{Award \(F\) to \(\mathcal P\) and cover \(\mathcal P\)'s noncoin goods}: give \(F\) to a best coin-unit bidder in \(\mathcal P\), separate \(\mathcal P\)'s classes via Lemma~\ref{lem:ref-menu}, and give \(\mathcal Z\) coordinatewise covers so \(\mathcal Z\) envies nobody in \(\mathcal P\).
\item \emph{Settle \(\mathcal Z\)'s noncoin remainders and tails}: separate nonzero \(\mathcal Z\)-classes via Lemma~\ref{lem:ref-menu}, then absorb noncoin tails via turn-taking plus cheapest-good reserves (Case~1) or direct congruence padding onto an unenvied zero projection (Case~2).
\item \emph{Pay final coins to \(\mathcal P\) and distribute full rounds}: pay every member of \(\mathcal P\) enough coins to dominate any bounded \(\mathcal Z\)-bundle plus the coin tail, distribute remaining stocks in full rounds among positive valuers, and place the coin tail on the selected unenvied \(\mathcal Z\)-bundle.
\end{enumerate}

Take the integers
\begin{equation}\label{eq:mixed-budget}
\begin{aligned}
 A&=\left\lceil20(n+q^2)b/\sigma_\gamma\right\rceil,&
 U&=s(A-1),& L&=\lceil U/\eta\rceil,\\
 D&=s(A+q-1)+qL+b,& Q&=\lceil D/\eta\rceil,\\
 M&=A+(2p-1)Q+p(p-1).&&
\end{aligned}
\end{equation}
Let \(J_0\) consist of \(c\) and all other types with at least \(A\) copies. For each \(z\in J_0\setminus\{c\}\) set \(l_z=\lfloor(k_z-A)/q\rfloor\). We first prepare bundles for \(\mathcal Z\) and a pool \(F\) that nobody in \(\mathcal Z\) envies.

\emph{Case 1: every agent in \(\mathcal Z\) has \(\sum_{z:v_{iz}>0}l_z\ge L\).} Take \(J=J_0\). Each agent chooses a favorite integer bundle from the common menu \(0\le x_z\le l_z,\ \sum_zx_z\le L\), using only positive-price goods and breaking ties identically within each projected class. Her choice contains \(L\) goods, worth at least \(\eta L\ge U\). The awards are weak EF and cost at most \(ql_z\) copies of \(z\), leaving the reserved \(A\). Let \(F\) contain all outside goods, at most \(U\) items. Every \(\mathcal Z\)-projection is nonzero, and each class holds identical bundles of its positive-price \(J\)-goods.

\emph{Case 2: some \(i_0\in\mathcal Z\) has sum below \(L\).} Delete from \(J_0\) all coordinates valued positively by \(i_0\), obtaining \(J\ni c\), and run Lemma~\ref{lem:exchanges} in \(\mathcal Z\). This leaves an unenvied pool \(F\) and a zero projection \(i_0\). A deleted stock is at most \(A+q-1+ql_z\), while an originally outside stock is below \(A\). If \(r=|J\setminus\{c\}|\), the outside total is therefore at most
\[
 (s-r)(A+q-1)+q(L-1).
\]

\paragraph{The positive valuers and their cover.}
Choose \(w\in\mathcal P\) maximizing \(v_i(F)/v_i(c)\), give her \(F\), and give every other member of \(\mathcal P\) \(d=\lfloor v_w(F)/v_w(c)\rfloor\le Q\) coins. In the winner's projected class \(W\), give each nonwinner a further
\[
 \left\lceil\frac{v_w(F)-d v_w(c)}{v_w(h_W)}\right\rceil\le b
\]
copies of \(h_W\). Nobody in \(W\) envies \(w\); every reverse deficit is less than one \(h_W\), and every good held by a nonwinner is worth at least \(h_W\). Thus \(W\) satisfies Lemma~\ref{lem:positive-additions}; the other \(\mathcal P\)-classes hold identical coin bundles. Apply the reference-\(W\) menu of Lemma~\ref{lem:ref-menu} at \(T=b+1\) \emph{only among the projected classes in \(\mathcal P\)}. It covers the possible one-coin envy and the correction, so the positive valuers are EFX, with weak EF across their classes.

Let \(S_i\) be agent \(i\)'s menu and correction goods, excluding \(F\) and the \(d\) coins. For each noncoin \(z\in J\), give every \(\mathcal Z\)-agent who values \(z\) another
\[
 K_z=\max_{i\in\mathcal P}(S_i)_z
 \ \le\ 2\Phi(b+1)+b
\]
copies. These additions are weak EF within \(\mathcal Z\), common and positive within each class, and cover every positive valuer's \(S_i\) coordinatewise. Since each \(\mathcal Z\)-agent already weakly preferred her bundle to \(F\) and ignores coins, all comparisons from \(\mathcal Z\) to \(\mathcal P\) are now EF. Subsequent nonnegative additions only to \(\mathcal Z\) preserve them. The menu, correction and covers together cost at most \(n(2\Phi(b+1)+b)\) copies per type.

\paragraph{Completing the zero valuers' bundles.}
Deleting \(c\) changes neither a \(\mathcal Z\)-projection nor its angular bounds. In both cases apply the reference menu of Lemma~\ref{lem:ref-menu} at \(T=b+1\) for each nonzero \(\mathcal Z\)-class, using only \(\mathcal Z\). Between any two distinct nonzero classes the two corresponding menus give a total margin at least \(2b+2\) in Euclidean units. The total cost is at most \(2q^2\Phi(b+1)\) per type. These menus are common positive additions within each class.

In Case~1, reserve \(|C|B_C\) copies of the cheapest positive type of each class \(C\), where \(B_C=\lfloor1/h\rfloor\le b\) and \(h\) is its price in the maximum-one projected units. Set aside the tails of the remaining noncoin stocks modulo the numbers of all positive valuers. The other stocks form full rounds. The agents in \(\mathcal Z\) take turns picking a favorite positive tail item, retiring when none remains. Pairing an observer's \(j\)th pick with a competitor's \((j+1)\)st pick shows that the added envy is at most one in maximum-one projected units on \(J\) (hence also in projected Euclidean units on \(J\), since a maximum-one vector has Euclidean norm at least one).

Within each class the spread from these picks is at most one. Distribute its reserve as in the proof of Theorem~\ref{th:efx}: to a member \(x\) above the minimum give \(B_C-\lfloor x/h\rfloor\) copies, then distribute the remaining reserve in common rounds and one extra copy to each of the lowest members as needed. The final spread is at most \(h\), and no member receives more than \(2b\) reserve copies. All allocated goods thus far are positive to their holder's class. The initial class comparisons were weak EF, so across distinct classes the remaining margin is at least \(2b+2-1-2b=1\). Any tail items left after the picks are ignored by all of \(\mathcal Z\). Rotate strict envy cycles within \(\mathcal Z\) and give these goods to an unenvied bundle; since all interclass comparisons in \(\mathcal Z\) are strict EF, every strict envy cycle lies within a single class, so strict interclass margins persist and the recipient remains lowest in value within her class. The remaining noncoin stocks form full rounds; their additions are common and positive within each class, preserving the within-class deletion checks and the unenvied status within the recipient's class.

In Case~2, the menus cover the old cross-class deficits of at most \(b\) between nonzero classes from Lemma~\ref{lem:exchanges}(4). Rotate envy cycles within the zero projections to choose an unenvied bundle; this keeps the set of their bundles and does not lower anyone's utility. Every zero projection other than the chosen one receives nothing further, since it ignores all retained goods and the coin, and receives no rounds. By Lemma~\ref{lem:exchanges}(5) every agent of \(\mathcal Z\) views those bundles as EFX for the rest of the construction, because her own utility only increases. For a noncoin retained type \(z\), let \(q_z\) count its positive valuers in \(\mathcal Z\), \(d_z\) count all its positive valuers, and \(k'_z\) be its remaining stock. If \(q_z>0\), take the least integer \(K_z\ge q_z(q_z+b)\) congruent to \(k'_z\) modulo \(d_z\). Give each of these \(q_z\) agents \(\lfloor K_z/q_z\rfloor\) copies and give the remainder \(K_z\bmod q_z\) to the chosen zero projection. The per-type cost is \(K_z<q_z(q_z+b)+d_z\); if \(q_z=0\), give just the tail modulo \(d_z\) to that projection. The remaining stocks form full rounds. For any positive coordinate the common award exceeds the zero projection's tail by at least \(b+1\), so a nonzero observer of unit direction \(u\) gains at least \((b+1)\norm u_1\ge b+1\) against that projection. This covers the old deficit \(b\). These additions are weak EF among the nonzero classes and positive and common within each, so Lemma~\ref{lem:positive-additions} applies. The zero projections ignore all these goods.

Write \(\Phi_b=\Phi(b+1)\). The per-type costs beyond the initial quotas and the coin payments below are at most
\[
 \begin{aligned}
 C_{\rm bank}&=2(n+q^2)\Phi_b+nb+qb+n,\\
 C_{\rm zero}&=2(n+q^2)\Phi_b+nb+2qb+q^2+n .
 \end{aligned}
\]
These include the positive menu and covers, the zero menus, the reserves or exchange witnesses and the congruence corrections including tails. Since \(\Phi_b\le6b/\sigma_\gamma\), both are at most \(A\) in~\eqref{eq:mixed-budget}; in particular the reserves and the specified \(K_z\) fit in the available stocks.

\paragraph{The final coin payment.}
Separate the bounded allocations just constructed from the full rounds still to be distributed. Every \(\mathcal Z\)-bundle has at most \(D\) noncoin items in its bounded part. In Case~1 there are at most \(L+rA\le D\). In Case~2, the outside count above plus at most \(A\) items on each of the \(r\) retained noncoin coordinates is at most \(D\). This counts outside and retained coordinates once each, including all noncoin tails.

Pay \(Q+p-1\) coins to every agent in \(\mathcal P\). The pool compensation and this common payment together cost at most
\[
 (p-1)d+p(Q+p-1)\le(2p-1)Q+p(p-1)=M-A ,
\]
leaving at least \(A\) coins to cover the positive menu and corrections on \(c\). Distribute the remaining stocks in full rounds among each type's positive valuers. Every observer receives the full share on every coordinate she values, so the rounds are weak EF across the entire population and common positive additions within each projected class. Fewer than \(p\) coins remain. Give them to the selected unenvied \(\mathcal Z\)-bundle (a lowest bundle of its class in Case~1, a zero projection in Case~2). All \(\mathcal Z\)-agents ignore these coins. A positive valuer's \(Q\) coins cover the at most \(D\) noncoin items in any bounded \(\mathcal Z\)-bundle, and her extra \(p-1\) coins cover its coin tail. Thus both cross-population comparisons are EF; all internal comparisons were already checked. This proves complete EFX with the budget~\eqref{eq:mixed-budget}. Since \(A=O((n+q^2)/(\eta\sqrt\gamma))\) and \(Q=O(qtA/\eta^2)\), substitution gives Theorem~\ref{th:one}(2).

\subsection{A single positive valuer}\label{subsec:mixed-single}

If \(\mathcal P=\{a\}\), take
\begin{equation}\label{eq:single-budget}
 A_1=\lceil64n^2 b/\sigma_\gamma\rceil,\qquad
 M_1=\left\lceil\frac{s(A_1-1)}{\eta}\right\rceil .
\end{equation}
Let \(J\) contain \(c\) and the other stocks of size at least \(A_1\). Run Lemma~\ref{lem:exchanges} in \(\mathcal Z\), give \(F\) to \(a\), and apply the reference menu of Lemma~\ref{lem:ref-menu} at \(T=b+1\) for every nonzero \(\mathcal Z\)-class, using only \(\mathcal Z\). Give each nonzero projection \(n+b\) copies on each positive \(J\)-coordinate. The same comparison argument as above gives EFX within \(\mathcal Z\). The zero projections receive nothing further, so Lemma~\ref{lem:exchanges}(5) covers all comparisons toward their bundles. Distribute the abundant noncoin goods in full rounds among all their positive valuers, and give all tails to \(a\). Every \(\mathcal Z\)-agent originally weakly preferred her bundle to \(F\); her extra coordinate copies cover any tail she values. Hence all comparisons toward \(a\) are EF.

Give \(a\) all the coins. Before full rounds, a retained noncoin type contributes at most
\[
 2q^2\Phi(b+1)+qb+q(n+b)
 \le15n^2b/\sigma_\gamma\le A_1-1
\]
items to all \(\mathcal Z\)-bundles together; each outside type has at most \(A_1-1\) items in total. Thus any bounded \(\mathcal Z\)-bundle contains at most \(s(A_1-1)\) items, including all menu and witness goods. Agent \(a\)'s \(M_1\) coins cover this value, and full rounds are weak EF. No participation by \(a\) in the menus is needed. In particular \(M_1=O(n^2t/(\eta^2\sqrt\gamma))\).

\end{document}